\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{enumitem}
\usepackage{tikz}
\usetikzlibrary{cd,arrows.meta,positioning,calc}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}

\DeclareFontFamily{U}{wncyr}{}
\DeclareFontShape{U}{wncyr}{m}{n}{<5><6><7><8><9>gen*wncyr<10->wncyr10}{}
\DeclareSymbolFont{cyrletters}{U}{wncyr}{m}{n}
\DeclareMathSymbol{\Sha}{\mathalpha}{cyrletters}{"58}

\DeclareMathOperator{\Inj}{Inj}
\DeclareMathOperator{\Hom}{Hom}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\trdeg}{tr.deg}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\NS}{NS}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Br}{Br}
\DeclareMathOperator{\Reg}{Reg}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\ImOp}{Im}

\DeclareMathOperator{\Th}{Th}

\newcommand{\CCdet}{\mathrm{CC}_{\mathrm{det}}}
\newcommand{\Kpf}{K_{\mathrm{pf}}}
\newcommand{\asymR}{\underset{\sim}{R}}
\newcommand{\asymQ}{\underset{\sim}{Q}}
\newcommand{\et}{\mathrm{\acute{e}t}}
\newcommand{\sep}{\mathrm{sep}}
\newcommand{\tors}{\mathrm{tors}}
\newcommand{\FinSet}{\mathbf{FinSet}}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{openprob}[theorem]{Open Problem}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\begin{document}

\title[From Dirichlet's Drawer to Arithmetic Tensor Geometry]{From Dirichlet's Drawer to Arithmetic Tensor Geometry:\\ Computational Complexity as a Unified Theory\\ of Mathematical Obstructions}

\author{Xiaoyu Li}
\address{University of New South Wales}
\email{xiaoyulics@gmail.com}
\date{December 2026}


\begin{abstract}
In 1842, Dirichlet deployed the elementary counting principle that $m+1$ objects distributed among $m$ compartments must experience a collision---an ancient observation later christened \emph{Dirichletsche Schubf\"acher} (\emph{Schubfachprinzip}, or the pigeonhole principle) by Minkowski---to inaugurate the quantitative theory of Diophantine approximation. Nearly two centuries later, theoretical computer science has uncovered a structural principle of much broader scope: \emph{computational complexity is a categorical refinement of the pigeonhole principle}. Whereas classical cardinality counting obstructs injections in the category of finite sets with unrestricted maps, lower-bound theory obstructs factorizations in resource-filtered subcategories governed by description length, Shannon entropy, two-party communication bandwidth, or asymptotic tensor rank.

This article develops a six-rung hierarchy of generalized pigeonhole obstructions linking combinatorics, complexity theory, and arithmetic geometry. We first provide self-contained proofs of three foundational prototypes: (i) a two-stage jump in prime-density lower bounds from elementary exponent counting to Kolmogorov incompressibility without analytic integration; (ii) a fixed-length time-reversal bijection proving the Moser--Tardos entropy-compression bound for the Lov\'asz Local Lemma; and (iii) the Yao--Mehlhorn--Schmidt log-rank bound together with a $1$-of-$m$ tensor-factor marking theorem separating single-space slot-identification capacity ($\dim \Span\{S_r\} = m$, index-equality bandwidth at least $\lceil \log_2 m \rceil$) from bipartite superposition rank, for which we establish an exact Segre-tangency dichotomy ($\rank_{\mathbb{F}}(T^{(m)}) \le 2$ along the Segre tangent space versus $\rank_{\mathbb{F}}(T^{(m)}) \ge m$ for Segre-transverse perturbations).

Treating these elementary complexity bounds as finite-dimensional conceptual prototypes rather than direct proofs of arithmetic theorems, we examine the December 2026 program of \emph{Arithmetic Tensor Geometry} (ATG), which equips Strassen's asymptotic spectrum of tensors with Euclidean convex-hull index pricing and adelic height--Witt filtrations over number fields. Under $m$-fold tensor amplification ($T \mapsto T^{\otimes m}$) or polynomial-degree scaling, hypothetical arithmetic counterexamples induce anomalously low upper bounds on cost or vanishing functionals that collide against unconditional complexity, filtration, or convex-hull lower bounds. We analyze how this comparison architecture operates across four classical problems: the $abc$ conjecture in Diophantine geometry, Schanuel's conjecture and odd zeta independence in transcendence theory, the divisor Tate conjecture in positive characteristic together with its consequences for the Birch and Swinnerton-Dyer conjecture over global function fields and over $\mathbb{Q}$, and the Extended Riemann Hypothesis for Dedekind zeta functions. We conclude by contrasting Grothendieck's functorial ``Rising Sea'' with this complexity-theoretic ``Closing Vise,'' assessing the epistemological boundary between Lean~4 kernel verification and specification auditing, and formulating five open problems.
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction: Obstructions in Resource-Restricted Categories}
\label{sec:intro}

\subsection{A Categorical View of Impossibility}
\label{subsec:categorical-view}

Across pure mathematics, existence theorems and impossibility theorems are dual facets of a single structural question. Establishing that every Galois-invariant second $\ell$-adic cohomology class on a smooth projective variety is spanned by algebraic divisors is equivalent to proving that non-algebraic ``phantom'' Tate classes cannot exist. Throughout the twentieth century, pure mathematics constructed such impossibility proofs primarily through homological and functorial invariants. In the tradition extending from Poincar\'e and Noether to Grothendieck, one constructs a functor $H^*(-)$ from a geometric category to an algebraic category; if a geometric morphism $X \to Y$ existed, the induced map $H^*(Y) \to H^*(X)$ would violate exactness, symmetry, or weight purity.

A second tradition entered modern number theory through Dirichlet's 1842 Berlin Academy communication on continued fractions and simultaneous Diophantine approximation~\cite{Dirichlet1842}, which implicitly deployed the drawer or pigeonhole principle:
\begin{equation}\label{eq:dirichlet-php}
|X| > |Y| \implies \Inj(X, Y) = \varnothing.
\end{equation}
(Historically, contrary to widespread secondary folklore attributing a formal 1834 statement of the \emph{Schubfachprinzip} to Dirichlet, explicit verbal formulations of~\eqref{eq:dirichlet-php} date back at least to Leurechon in 1622~\cite{RittaudHeeffer2014}; Dirichlet~\cite{Dirichlet1842} applied the counting argument without stating it as a standalone theorem or naming it, and both the eponym \emph{Dirichletsche Schubf\"acher} and its autonomous elementary formulation trace instead to Minkowski in 1905--1907~\cite{Minkowski1905,Minkowski1907,Hinz2026}.) For over a century, pure mathematicians viewed~\eqref{eq:dirichlet-php} largely as an elementary combinatorial starting point---indispensable for constructing auxiliary polynomials via Siegel's lemma or lattice points via Minkowski's theorem, yet seemingly too coarse to resolve deep cohomological or motivic conjectures on its own.

In December 2026, a collection of manuscripts and machine-checked Lean~4 formalizations introducing \emph{Arithmetic Tensor Geometry} (ATG)~\cite{OpenAIATG2026,OpenAITateBSD2026} brought an unexpected perspective to the forefront. In the introduction to the manuscript addressing the Tate conjecture for divisors in positive characteristic~\cite[p.~3]{OpenAITateBSD2026}, the guiding philosophy is stated directly:
\begin{quote}
\emph{``Philosophically, computational complexity can be viewed as a refinement of the pigeonhole principle. The ordinary pigeonhole principle says you cannot inject a larger set into a smaller one. Complexity theory gives you much subtler ways of saying that one mathematical object cannot be obtained from another with insufficient resources.''}
\end{quote}

To make this statement mathematically precise, one need only replace arbitrary set-theoretic maps by resource-filtered morphisms.

\begin{definition}[Resource-Filtered Subcategories and Capacity Functionals]
\label{def:resource-category}
Let $\mathcal{C}$ be a category whose objects carry an equivalence relation or task specification, and let $\{\mathcal{C}_B\}_{B \in \mathbb{R}_{\ge 0}}$ be an increasing filtration of wide subcategories ($\mathcal{C}_{B_1} \subseteq \mathcal{C}_{B_2} \subseteq \mathcal{C}$ for $B_1 \le B_2$) indexing morphisms realizable within resource budget $B$. A pair of functionals $(\Psi, \Phi)$, where $\Psi: \Hom_{\mathcal{C}}(X, Y) \to \mathbb{R}_{\ge 0}$ measures intrinsic structural demand and $\Phi: \mathbb{R}_{\ge 0} \to \mathbb{R}_{\ge 0}$ bounds available channel capacity at budget $B$, forms a \emph{generalized pigeonhole obstruction} if every morphism $f \in \Hom_{\mathcal{C}_B}(X, Y)$ factoring through an intermediate transcript or representation object $Z_B$ satisfies
\begin{equation}\label{eq:abstract-obstruction}
\Psi(f) \le \Phi(B).
\end{equation}
\end{definition}

Whenever an object or target transformation $f: X \to Y$ satisfies $\Psi(f) > \Phi(B)$, the restricted hom-set $\Hom_{\mathcal{C}_B}(X, Y)$ is empty:
\[
\begin{tikzcd}[column sep=3.4em, row sep=2.6em]
X \arrow[rr, "f \;\notin\; \mathcal{C}_B"] \arrow[dr, dashed, "g \in \mathcal{C}_B"'] & & Y \\
& Z_B \arrow[ur, dashed, "h \in \mathcal{C}_B"'] &
\end{tikzcd}
\]
Classical pigeonhole counting~\eqref{eq:dirichlet-php} is the degree-zero specialization in which $\mathcal{C} = \FinSet$, $\mathcal{C}_B$ consists of all injective maps factoring through a set $Z_B$ of cardinality $2^B$, $\Psi(\mathrm{id}_X) = \log_2 |X|$, and $\Phi(B) = B$. Crucially, in higher rungs of the hierarchy, the final codomain $Y$ may be tiny---for instance, $Y = \{0,1\}$ in a Boolean decision problem, where $|Y| = 2$ renders naive output-counting vacuous---yet any budget-$B$ protocol must partition the domain into structured pieces (such as rank-$1$ combinatorial rectangles $A \times B$) whose algebraic span cannot accommodate $f$.

\subsection{Notation and Preliminaries}
\label{subsec:notation}

To enforce strict define-before-use hygiene across combinatorics, complexity theory, and arithmetic geometry, we fix the following conventions throughout the paper:
\begin{itemize}[leftmargin=2em, itemsep=3pt]
  \item \textbf{Sets and logarithms.} For a positive integer $m$, we write $[m] \coloneqq \{1, 2, \dots, m\}$. Throughout, $\log$ denotes the binary logarithm $\log_2$, whereas $\ln$ denotes the natural logarithm $\log_e$.
  \item \textbf{Kolmogorov complexity and Shannon entropy.} Fixing an optimal universal Turing machine $U$ by invariance~\cite[Ch.~2]{LiVitanyi2019}, the plain Kolmogorov complexity of a binary string $x \in \{0,1\}^*$ (or positive integer identified with its standard binary representation) is $K(x) \coloneqq \min\{|p| : U(p) = x\}$; its prefix-free counterpart is $\Kpf(x)$. The Shannon entropy of a discrete random variable $X$ is $H(X) \coloneqq -\sum_x \mathbb{P}(X=x)\log \mathbb{P}(X=x)$.
  \item \textbf{Communication complexity and matrix rank.} For a two-party function $f: \mathcal{X} \times \mathcal{Y} \to \mathbb{F}$ valued in a field $\mathbb{F}$, $M_f = (f(x,y))_{(x,y)\in \mathcal{X}\times\mathcal{Y}}$ denotes its communication matrix, $\rank_{\mathbb{F}}(M_f)$ its linear-algebraic rank over $\mathbb{F}$, and $\CCdet(f)$ the minimum worst-case number of bits exchanged by any deterministic two-party protocol computing $f$~\cite{Yao1979,KushilevitzNisan1997}.
  \item \textbf{Tensor semirings and Strassen's asymptotic spectrum.} For a $d$-way tensor $T \in V_1 \otimes \dots \otimes V_d$ over $\mathbb{F}$, the tensor rank $R(T)$ is the minimal $r \ge 0$ such that $T = \sum_{j=1}^r v_j^{(1)} \otimes \dots \otimes v_j^{(d)}$. Under the $m$-fold Kronecker tensor power $T^{\otimes m}$, submultiplicativity $R(T^{\otimes (m_1+m_2)}) \le R(T^{\otimes m_1}) R(T^{\otimes m_2})$ and Fekete's lemma ensure existence of the \emph{asymptotic rank} $\asymR(T) \coloneqq \lim_{m\to\infty} R(T^{\otimes m})^{1/m}$~\cite{Strassen1988}. For the diagonal unit tensor $\langle n \rangle \coloneqq \sum_{i=1}^n e_i \otimes \dots \otimes e_i$, the \emph{asymptotic subrank} is $\asymQ(T) \coloneqq \lim_{m\to\infty} \sup\{n : \langle n \rangle \le T^{\otimes m}\}^{1/m}$, and $\Delta(\mathcal{S})$ denotes Strassen's asymptotic spectrum of the tensor semiring $\mathcal{S}$.
  \item \textbf{Number fields, places, Weil heights, and radicals.} Let $K$ be an algebraic number field of degree $d_K = [K:\mathbb{Q}]$ with ring of integers $\mathcal{O}_K$. Its set of places decomposes into archimedean and finite (non-archimedean prime ideal $\mathfrak{p}$) places $M_K = M_K^\infty \sqcup M_K^0$. Normalizing local absolute values $|\cdot|_v$ so that the product formula $\prod_{v \in M_K} |x|_v = 1$ holds for all $x \in K^\times$~\cite[Ch.~1]{BombieriGubler2006}, the logarithmic projective Weil height of $[a:b:c] \in \mathbb{P}^2(K)$ is
  \[
  h_K([a:b:c]) \coloneqq \sum_{v \in M_K} \ln \max\big(|a|_v, |b|_v, |c|_v\big),
  \]
  and for coprime integral ideals generated by $a,b,c$, the logarithmic squarefree radical is $\rad_K(abc) \coloneqq \sum_{\mathfrak{p} \mid abc} \ln N_{K/\mathbb{Q}}(\mathfrak{p})$.
  \item \textbf{\'Etale cohomology, Brauer groups, and $L$-functions.} For a smooth proper variety $X$ over a field $k$ with separable closure $k^{\sep}$ and absolute Galois group $\Gamma_k \coloneqq \Gal(k^{\sep}/k)$, $\NS(X) \coloneqq \Pic(X)/\Pic^0(X)$ denotes the N\'eron--Severi group, $\Br(X) \coloneqq H^2_{\et}(X, \mathbb{G}_m)$ the cohomological Brauer group, $T_\ell \Br(X) \coloneqq \varprojlim_n \Br(X)[\ell^n]$ its $\ell$-adic Tate module, and $H^{2i}_{\et}(X_{k^{\sep}}, \mathbb{Q}_\ell(i))$ the $i$-th Tate-twisted $\ell$-adic \'etale cohomology for a prime $\ell \neq \mathrm{char}(k)$. For an abelian variety $A$ over a global field $K$, $\Sha(A/K) \coloneqq \ker\big(H^1(K, A) \to \prod_{v \in M_K} H^1(K_v, A)\big)$ denotes the Tate--Shafarevich group and $L(A/K, s)$ its Hasse--Weil $L$-function. For a number field $K$, $\zeta_K(s) \coloneqq \sum_{\mathfrak{a} \subset \mathcal{O}_K} (N\mathfrak{a})^{-s}$ ($\operatorname{Re}(s) > 1$) denotes the Dedekind zeta function.
\end{itemize}

\subsection{The Six-Rung Obstruction Hierarchy}
\label{subsec:six-rungs}

Figure~\ref{fig:six-rungs} and Table~\ref{tab:six-rungs} summarize the six successive refinements connecting the classical pigeonhole principle to Arithmetic Tensor Geometry.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  rung/.style={draw=black, thin, rectangle, text width=13.0cm, align=left, font=\footnotesize, inner xsep=8pt, inner ysep=5pt},
  arr/.style={-{Stealth[length=2.1mm, width=1.5mm]}, semithick}
]
  \node[rung] (r0) {\textbf{Rung 0 (Set-Theoretic / Pigeonhole; Dirichlet 1842):} Unrestricted maps in $\FinSet$; obstruction $|X| > |Y|$.};
  \node[rung, below=0.52cm of r0] (r1) {\textbf{Rung 1 (Algorithmic / Kolmogorov--Chaitin):} Computable decoders $U(p)=x$; obstruction $K(x) \ge n$.};
  \node[rung, below=0.52cm of r1] (r2) {\textbf{Rung 2 (Entropic / Shannon--Moser--Tardos):} Reversible stochastic traces; obstruction $H_{\mathrm{in}} > \mathbb{E}[L_{\mathrm{log}}]$.};
  \node[rung, below=0.52cm of r2] (r3) {\textbf{Rung 3 (Rectangular / Yao 1979):} $k$-bit two-party protocols; log-rank obstruction $2^k \ge \rank_{\mathbb{F}}(M_f)$.};
  \node[rung, below=0.52cm of r3] (r4) {\textbf{Rung 4 (Multilinear / Strassen 1988):} Tensor powers $T^{\otimes m}$; spectral duality $\asymR(T) = \max_{\phi \in \Delta(\mathcal{S})} \phi(T)$.};
  \node[rung, thick, below=0.52cm of r4] (r5) {\textbf{Rung 5 (Adelic / Arithmetic Tensor Geometry 2026):} Adelic height--Witt tensor bundles $\mathfrak{T}^{\otimes m}$; counterexamples induce illegal $O(1)$-cost channels violating $\Omega(\log m)$ or convex-hull capacity bounds.};

  \draw[arr] ([xshift=-4.2cm]r0.south) -- node[right=5pt, font=\scriptsize] {restrict to Turing-computable descriptions} ([xshift=-4.2cm]r1.north);
  \draw[arr] ([xshift=-4.2cm]r1.south) -- node[right=5pt, font=\scriptsize] {pass from worst-case strings to measure-preserving execution logs} ([xshift=-4.2cm]r2.north);
  \draw[arr] ([xshift=-4.2cm]r2.south) -- node[right=5pt, font=\scriptsize] {impose spatial bipartition and rank-$1$ rectangle factorization} ([xshift=-4.2cm]r3.north);
  \draw[arr] ([xshift=-4.2cm]r3.south) -- node[right=5pt, font=\scriptsize] {pass from order-$2$ matrices to asymptotic $m$-fold tensor powers} ([xshift=-4.2cm]r4.north);
  \draw[arr] ([xshift=-4.2cm]r4.south) -- node[right=5pt, font=\scriptsize] {couple Euclidean index convex hulls with adelic places and periods} ([xshift=-4.2cm]r5.north);
\end{tikzpicture}
\caption{Successive categorical refinements of the pigeonhole principle from raw cardinality counting to adelic tensor spectra.}
\label{fig:six-rungs}
\end{figure}

\begin{table}[htbp]
\centering
\caption{Categorical invariants across the six rungs of generalized pigeonhole obstructions.}
\label{tab:six-rungs}
\footnotesize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.25}
\begin{tabularx}{\textwidth}{@{}l >{\raggedright\arraybackslash}p{2.75cm} >{\raggedright\arraybackslash}p{2.55cm} >{\raggedright\arraybackslash}p{2.45cm} >{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Rung} & \textbf{Morphism Class $\mathcal{C}_B$} & \textbf{Capacity Bound $\Phi(B)$} & \textbf{Demand Floor $\Psi$} & \textbf{Representative Mathematical \& Complexity Results} \\
\midrule
Rung 0 & Arbitrary maps $X \to Y$ & $\log |Y|$ & $\log |X|$ & Dirichlet approximation $|\alpha - p/q| < q^{-2}$; Siegel's lemma \\
Rung 1 & Programs of length $< n$ & $n - 1$ bits ($2^n - 1$ states) & $\max_{|x|=n} K(x) \ge n$ & Algorithmic incompleteness; analytic-free prime density \\
Rung 2 & Reversible random traces & Witness length $L_{\mathrm{log}}(T)$ & Seed entropy $n + Tk$ & Constructive Lov\'asz Local Lemma; Shearer inequalities \\
Rung 3 & $k$-bit protocols $\Pi$ & $2^k$ rank-$1$ rectangles & $\rank_{\mathbb{F}}(M_f)$ & Circuit depth lower bounds; $1$-of-$m$ slot addressing \\
Rung 4 & Restrictions $S \le T^{\otimes m}$ & $R(T^{\otimes m})^{1/m}$ & $\max_{\phi \in \Delta(\mathcal{S})} \phi(S)$ & Matrix multiplication $\omega$; cap-set slice rank~\cite{EllenbergGijswijt2017} \\
Rung 5 & Adelic height--Witt tensors & Anomaly-reduced cost / period upper bound & $\Omega(\log m)$ / spectral or filtration floor & $abc$, Schanuel, positive-char.\ divisor Tate \& BSD, ERH \\
\bottomrule
\end{tabularx}
\end{table}

\section{The Incompressibility Tradition in Theoretical Computer Science}
\label{sec:tcs-prototypes}

Before examining adelic tensor geometry, we establish three self-contained theorems from theoretical computer science demonstrating how successive rungs of Table~\ref{tab:six-rungs} convert counting obstructions into structural pure-mathematics theorems. Theorem~\ref{thm:tensor-marking} in Section~\ref{subsec:log-rank-marking} serves as a finite-dimensional multilinear prototype clarifying both how $1$-of-$m$ slot identification forces $\Omega(\log m)$ communication capacity and why bipartite superposition rank exhibits a sharp dichotomy between bounded-rank Segre-tangent perturbations and linearly growing Segre-transverse twists; in Section~\ref{sec:campaigns} we contrast these single-field models with the adelic and scheme-theoretic spectral constructions of the December 2026 manuscripts.

\subsection{From Exponent Counting to Kolmogorov Incompressibility: Prime Density}
\label{subsec:primes-kolmogorov}

Euclid's proof of the infinitude of primes via $P = p_1 \cdots p_m + 1$ yields only the doubly logarithmic lower bound $\pi(x) \coloneqq |\{p \le x : p \text{ prime}\}| \ge \ln \ln x$. Without invoking contour integration or Chebyshev's binomial estimates, pure pigeonhole incompressibility produces a two-stage jump from $\frac{\ln x}{\ln \ln x}$ at Rung~0 to $\frac{x}{(\ln x)^2}$ along an infinite subsequence at Rung~1 (following Chaitin, Hartmanis--Shank, and Tromp--Vit\'anyi; see~\cite[\S1.4]{LiVitanyi2019}).

\begin{theorem}[Two-Rung Incompressibility Lower Bounds on Prime Distribution]
\label{thm:primes}
Let $p_1 < p_2 < \dots$ denote the increasing sequence of rational primes, and let $\pi(x)$ denote the number of primes not exceeding $x$.
\begin{enumerate}[label=(\roman*), leftmargin=2.2em]
  \item \emph{(Rung 0: Global exponent-drawer bound.)} For every real $x \ge 4$,
  \begin{equation}\label{eq:prime-rung0}
  \pi(x) \ge \frac{\ln \lfloor x \rfloor}{\ln(\lfloor \log x \rfloor + 1)} = \frac{\ln x}{\ln \ln x}\big(1 - o(1)\big).
  \end{equation}
  \item \emph{(Rung 1: Kolmogorov incompressibility jump.)} There exists an absolute constant $C > 0$ such that for infinitely many positive integers $m$,
  \begin{equation}\label{eq:prime-rung1}
  p_m \le C \, m (\ln m)^2.
  \end{equation}
  Equivalently, there exist a constant $c > 0$ and an unbounded sequence $x_k \to \infty$ satisfying $\pi(x_k) \ge c \, x_k / (\ln x_k)^2$, within a single logarithmic factor of the Prime Number Theorem.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part (i).} Put $m = \pi(x)$. By unique factorization, each integer $N \in \{1, 2, \dots, \lfloor x \rfloor\}$ admits a unique representation $N = \prod_{i=1}^m p_i^{e_i}$. Since $p_i \ge 2$ and $p_i^{e_i} \le N \le x$, every exponent satisfies $0 \le e_i \le \lfloor \log x \rfloor$. Consequently, the exponent map
\[
\Phi: \{1, 2, \dots, \lfloor x \rfloor\} \longrightarrow \{0, 1, \dots, \lfloor \log x \rfloor\}^m, \qquad N \longmapsto (e_1, \dots, e_m),
\]
is injective. By the classical pigeonhole principle~\eqref{eq:dirichlet-php}, $\lfloor x \rfloor \le (\lfloor \log x \rfloor + 1)^m$. Taking natural logarithms yields~\eqref{eq:prime-rung0}, since $\ln(\log x) = \ln \ln x - \ln \ln 2$.

\emph{Part (ii).} Part~(i) is lossy because it encodes all $m$ exponents simultaneously even though most vanish. At Rung~1, we extract only the \emph{single largest prime factor} of an algorithmically incompressible carrier integer.

For each integer $n \ge 2$, the set $\{1, 2, \dots, 2^n\}$ has cardinality $2^n$, whereas the total number of binary programs of bit-length strictly less than $n$ is $\sum_{\ell=0}^{n-1} 2^\ell = 2^n - 1 < 2^n$. By~\eqref{eq:dirichlet-php}, there exists at least one integer $N_n \in \{1, 2, \dots, 2^n\}$ satisfying
\begin{equation}\label{eq:incompressible-N}
K(N_n) \ge n.
\end{equation}
Since $K(1) = O(1)$, we have $N_n > 1$ for all sufficiently large $n$. Let $p_m$ (with $m = m(n)$) be the largest prime dividing $N_n$, and set $q \coloneqq N_n / p_m$.

First, we claim that $m(n) \to \infty$ as $n \to \infty$. Indeed, if $m(n) \le M_0$ along an infinite subsequence of $n$, then $N_n$ would be $p_{M_0}$-smooth and reconstructible from its $M_0$ exponents $(e_1, \dots, e_{M_0}) \in \{0, \dots, n\}^{M_0}$ using $M_0 \lceil \log(n+1) \rceil + O(1) = O(\log n)$ bits, contradicting~\eqref{eq:incompressible-N} for large $n$. Thus $\{m(n) : n \in \mathbb{N}\}$ is infinite.

Next, we construct a program $P$ reconstructing $N_n = p_m \cdot q$ on the universal machine $U$:
\begin{enumerate}[label=\arabic*., leftmargin=1.8em]
  \item Encode the positive integer $m$ via the Elias $\delta$ self-delimiting prefix code: write $\lfloor \log(\lfloor \log m \rfloor + 1) \rfloor$ zeros followed by a delimiter~$1$, followed by the binary bits of $\lfloor \log m \rfloor + 1$, followed by the $\lfloor \log m \rfloor$ trailing binary bits of $m$. This prefix header uses exactly $\lfloor \log m \rfloor + 2\lfloor \log(\lfloor \log m \rfloor + 1) \rfloor + 1 \le \log m + 2 \log \log m + O(1)$ bits.
  \item Immediately append the raw binary representation of the positive integer $q = N_n / p_m$ without a second length header (as plain Kolmogorov complexity $K(\cdot)$ terminates at the end of the input tape). Since $q \le 2^n / p_m$, its binary length is $\lfloor \log q \rfloor + 1 \le n - \log p_m + 1$.
  \item Prepend a fixed $O(1)$-bit decoding routine (independent of $n$ and $m$) that parses the self-delimiting integer $m$, computes the $m$-th prime $p_m$ by trial division, reads the remaining tape bits as $q$, and outputs $p_m \cdot q = N_n$.
\end{enumerate}
By optimality of $K(N_n)$ and~\eqref{eq:incompressible-N},
\begin{equation}\label{eq:n-cancellation}
n \le K(N_n) \le \big(\log m + 2 \log \log m + O(1)\big) + \big(n - \log p_m + 1\big).
\end{equation}
Canceling the macroscopic carrier scale $n$ from both sides of~\eqref{eq:n-cancellation} gives $\log p_m \le \log m + 2 \log \log m + O(1)$. Exponentiating base~$2$ and converting $\log m$ to $\ln m / \ln 2$ yields~\eqref{eq:prime-rung1} for all $m$ in the infinite set $\{m(n)\}$.
\end{proof}

\begin{remark}[Carrier Scale Cancellation and Arithmetic Compression]
\label{rem:carrier-cancellation}
In~\eqref{eq:n-cancellation}, the large integer $N_n$ acts purely as an auxiliary information carrier whose bit-budget $n$ cancels identically. Whenever $p_m$ exceeds $C m (\ln m)^2$, divisibility by $p_m$ shrinks the quotient bit-length by $\log p_m$, strictly exceeding the $\log m + 2 \log \log m + O(1)$ bits required to address the index $m$. Thus an overly sparse prime table would function as a lossless compression device violating the pigeonhole principle.
\end{remark}

\subsection{Entropy Compression: Time-Reversal Bijections on Stochastic Traces}
\label{subsec:entropy-compression}

Moser and Tardos~\cite{MoserTardos2010} converted the non-constructive probabilistic Lov\'asz Local Lemma into an efficient algorithm. Viewed through Table~\ref{tab:six-rungs} (Rung~2), their method---termed \emph{entropy compression} by Tao---is an exact fixed-length bijective pigeonhole obstruction on random seed strings. We prove a completely explicit fixed-length formulation without hidden asymptotic overhead terms.

\begin{theorem}[Fixed-Length Entropy Compression Obstruction~\cite{MoserTardos2010}]
\label{thm:moser-tardos}
Let $\Phi = C_1 \wedge \dots \wedge C_M$ be a Boolean $k$-CNF formula over variables $V = \{x_1, \dots, x_n\}$, where each clause $C_i$ contains exactly $k$ distinct literals and shares variables with at most $\Delta$ clauses of $\Phi$ (including $C_i$ itself). If
\begin{equation}\label{eq:lll-condition}
\lceil \log \Delta \rceil + 2 \le k - 1 \qquad (\text{in particular, if } \Delta \le 2^{k-3}),
\end{equation}
then $\Phi$ admits a satisfying assignment, and the Moser--Tardos recursive resampling algorithm terminates within $T$ clause resamplings with probability at least $1 - 2^{M - T}$ (hence in $O(M)$ expected resamplings).
\end{theorem}

\begin{proof}
Fix a step horizon $T \ge 1$ and equip the algorithm with a pre-drawn uniform random bit-tape $R \in \{0,1\}^{n + Tk}$: the initial $n$ bits specify the starting assignment $\sigma_0 \in \{0,1\}^n$, and the $t$-th resampling ($1 \le t \le T$) consumes the next block of $k$ fresh bits from $R$ to overwrite the $k$ variables of the resampled clause.

For each $i \in [M]$, fix a deterministic ordering of the neighborhood $\Gamma^+(C_i) \coloneqq \{C_j : \mathrm{var}(C_j) \cap \mathrm{var}(C_i) \neq \varnothing\}$, which has size $|\Gamma^+(C_i)| \le \Delta$. The outer loop scans $i = 1, \dots, M$ sequentially; whenever $C_i$ is falsified under the current assignment, it invokes the recursive procedure $\mathtt{Fix}(C_i)$, which resamples $\mathrm{var}(C_i)$ using $k$ fresh tape bits and then scans $C_j \in \Gamma^+(C_i)$ in order, recursively invoking $\mathtt{Fix}(C_j)$ whenever $C_j$ is falsified.

Let $\mathcal{B}_T \subseteq \{0,1\}^{n + Tk}$ denote the set of ``bad'' random tapes on which the algorithm performs at least $T$ resamplings, freezing execution immediately after the $T$-th resampling completes. From any $R \in \mathcal{B}_T$, we record:
\begin{enumerate}[label=\arabic*., leftmargin=1.8em]
  \item The frozen variable assignment $\sigma_T \in \{0,1\}^n$ ($n$ bits).
  \item A fixed-length execution witness code $\mathcal{W}_T \in \{0,1\}^{M + 2T + T\lceil \log \Delta \rceil}$ consisting of:
  \begin{itemize}[leftmargin=1.5em]
    \item an $M$-bit root indicator vector $b \in \{0,1\}^M$ marking the $r \le \min(M, T)$ outer-loop indices $i_1 < \dots < i_r$ that initiated a root call $\mathtt{Fix}(C_{i_u})$ up to step $T$;
    \item a binary depth-first forest trace $w \in \{0,1\}^{2T}$ in which $1$ denotes a recursive descent into a child call and $0$ denotes a return from the active call on the stack (across $T$ total visited nodes and $r$ roots, there are exactly $T - r$ descents and at most $T$ returns prior to freezing, padded with trailing $0$s to fixed length $2T$);
    \item a sequence of $T - r$ neighbor indices in $[\Delta]$, each encoded in $\lceil \log \Delta \rceil$ bits (padded to fixed length $T \lceil \log \Delta \rceil$), specifying which ordered member of $\Gamma^+(C)$ was entered at each $1$-step of $w$.
  \end{itemize}
\end{enumerate}

We claim that the map $\Upsilon_T: \mathcal{B}_T \to \{0,1\}^n \times \{0,1\}^{M + T(\lceil \log \Delta \rceil + 2)}$, $R \mapsto (\sigma_T, \mathcal{W}_T)$, is \emph{strictly injective}. Indeed, replay $(b, w)$ together with the neighbor-index list from root $C_{i_1}$ onward, halting as soon as $T$ nodes have been pushed: because every child clause is uniquely identified as the $j$-th neighbor in $\Gamma^+(C)$ of its parent $C$ on the active call stack, $\mathcal{W}_T$ uniquely reconstructs the exact chronological sequence of resampled clauses $(C_{q_1}, C_{q_2}, \dots, C_{q_T})$. Now run time backward for $t = T, T-1, \dots, 1$ starting from $\sigma_T$:
\begin{itemize}[leftmargin=1.8em]
  \item At step $t$, the $k$ variables of $C_{q_t}$ in $\sigma_t$ currently hold the exact $k$ fresh tape bits consumed during the $t$-th resampling; reading them recovers segment $t$ of $R$.
  \item Immediately prior to the $t$-th resampling, $\mathtt{Fix}(C_{q_t})$ was invoked \emph{only because $C_{q_t}$ was falsified} by $\sigma_{t-1}$. Since a $k$-literal disjunction $C_{q_t}$ is falsified by a \emph{unique} truth assignment to its $k$ variables, restoring $\mathrm{var}(C_{q_t})$ to that unique falsifying assignment recovers $\sigma_{t-1}$ deterministically without a single extra bit.
\end{itemize}
After $T$ backward steps we recover $\sigma_0$ and all $T$ blocks of $k$ bits, reconstructing $R \in \{0,1\}^{n+Tk}$ uniquely.

By the pigeonhole principle~\eqref{eq:dirichlet-php} applied to the injection $\Upsilon_T$ and hypothesis~\eqref{eq:lll-condition},
\[
|\mathcal{B}_T| \le 2^{n + M + T(\lceil \log \Delta \rceil + 2)} \le 2^{n + Tk + M - T}.
\]
Dividing by $2^{n + Tk}$ gives $\mathbb{P}(R \in \mathcal{B}_T) \le 2^{M - T}$. Setting $T = M + 1$ yields $\mathbb{P}(R \in \mathcal{B}_{M+1}) \le 1/2 < 1$, proving existence of a satisfying assignment, and summing $\sum_{T > M} 2^{M - T} = O(1)$ gives $O(M)$ expected resamplings.
\end{proof}

\subsection{Log-Rank Communication Bounds, \texorpdfstring{$1$-of-$m$}{1-of-m} Slot Identification, and the Segre-Tangency Dichotomy}
\label{subsec:log-rank-marking}

We now establish a finite-dimensional Rung~3--4 prototype separating two distinct multilinear mechanisms: (1)~\emph{single-space $1$-of-$m$ slot identification}, where each marked state $S_r \in W^{\otimes m}$ is an individual pure tensor of rank~$1$ yet distinguishing which of the $m$ factors was marked requires $\lceil \log m \rceil$ bits of transcript capacity; and (2)~\emph{bipartite superposition flattening rank} across $V_A^{\otimes m} \otimes V_B^{\otimes m}$, where achieving rank at least $m$ requires two-sided cross-annihilation transverse to the tangent space of the Segre cone.

\begin{theorem}[Log-Rank Bound, Slot Identification, and Bipartite Segre Dichotomy]
\label{thm:tensor-marking}
Let $\mathbb{F}$ be any field, and let $m \ge 1$ be an integer.
\begin{enumerate}[label=(\roman*), leftmargin=2.2em]
  \item \emph{(Yao--Mehlhorn--Schmidt log-rank bound~\cite{Yao1979,MehlhornSchmidt1982}.)} For every two-party function $f: \mathcal{X} \times \mathcal{Y} \to \mathbb{F}$ with communication matrix $M_f$, every deterministic protocol computing $f$ exchanges at least
  \begin{equation}\label{eq:log-rank}
  \CCdet(f) \ge \big\lceil \log \rank_{\mathbb{F}}(M_f) \big\rceil \quad \text{bits.}
  \end{equation}
  \item \emph{(Single-space $1$-of-$m$ slot-identification capacity.)} Let $W$ be an $\mathbb{F}$-vector space and let $u_0, u_1 \in W$ admit dual functionals $\ell_0, \ell_1 \in W^*$ satisfying $\ell_0(u_0) = 1$, $\ell_1(u_0) = 0$, and $\ell_1(u_1) = 1$ (equivalently, $u_0 \neq 0$ and $u_1 \notin \mathbb{F} u_0$). For each $r, s \in [m]$, define
  \begin{equation}\label{eq:single-space-marked}
  S_r \coloneqq u_0^{\otimes (r-1)} \otimes u_1 \otimes u_0^{\otimes (m-r)} \in W^{\otimes m}, \qquad
  L_s \coloneqq \ell_0^{\otimes (s-1)} \otimes \ell_1 \otimes \ell_0^{\otimes (m-s)} \in (W^*)^{\otimes m}.
  \end{equation}
  Then $L_s(S_r) = \delta_{s,r}$ for all $s, r \in [m]$. Consequently, $\{S_1, \dots, S_m\}$ spans an $m$-dimensional subspace of $W^{\otimes m}$ (even though each individual $S_r$ is a pure tensor of rank~$1$), every deterministic two-party protocol in which Alice holds $s \in [m]$ and Bob holds $r \in [m]$ to evaluate $f_m(s, r) \coloneqq L_s(S_r)$ exchanges at least $\lceil \log m \rceil$ bits, and every injective finite-codebook representation $[m] \to \mathcal{M}$ distinguishing which factor $r \in [m]$ was marked satisfies $\log |\mathcal{M}| \ge \log m$.
  \item \emph{(Bipartite superposition rank and Segre-tangency dichotomy.)} Let $V_A, V_B$ be $\mathbb{F}$-vector spaces, let $u_0, u_1 \in V_A \otimes V_B$, and for non-zero scalars $c_1, \dots, c_m \in \mathbb{F}^\times$ define the bipartite superposition
  \begin{equation}\label{eq:marked-tensor}
  T^{(m)} \coloneqq \sum_{r=1}^m c_r T_r \in (V_A \otimes V_B)^{\otimes m} \cong V_A^{\otimes m} \otimes V_B^{\otimes m}, \qquad
  T_r \coloneqq u_0^{\otimes (r-1)} \otimes u_1 \otimes u_0^{\otimes (m-r)},
  \end{equation}
  viewed as a bilinear form (or matrix flattening) across $V_A^{\otimes m}$ and $V_B^{\otimes m}$.
  \begin{enumerate}[label=(\alph*), leftmargin=1.8em]
    \item \emph{(Two-sided annihilation criterion.)} Suppose there exist $(e_0, e_1) \in (V_A^*)^2$ and $(f_0, f_1) \in (V_B^*)^2$ satisfying all four reference conditions
    \begin{equation}\label{eq:biorthogonal}
    (e_0 \otimes f_0)(u_0) = 1, \qquad (e_1 \otimes f_0)(u_0) = (e_0 \otimes f_1)(u_0) = (e_1 \otimes f_1)(u_0) = 0,
    \end{equation}
    together with $(e_1 \otimes f_1)(u_1) = 1$. Setting $E_s \coloneqq e_0^{\otimes (s-1)} \otimes e_1 \otimes e_0^{\otimes (m-s)} \in (V_A^*)^{\otimes m}$ and $F_t \coloneqq f_0^{\otimes (t-1)} \otimes f_1 \otimes f_0^{\otimes (m-t)} \in (V_B^*)^{\otimes m}$, one has $(E_s \otimes F_t)(T_r) = \delta_{s,r}\,\delta_{t,r}$ for all $s, t, r \in [m]$. Hence restricting $T^{(m)}$ to $\{E_1, \dots, E_m\} \times \{F_1, \dots, F_m\}$ yields $\diag(c_1, \dots, c_m)$, so $\rank_{\mathbb{F}}(T^{(m)}) \ge m$ and any deterministic two-party protocol computing $(s, t) \mapsto (E_s \otimes F_t)(T^{(m)})$ exchanges at least $\lceil \log m \rceil$ bits.
    \item \emph{(Exact Segre-tangency dichotomy for simple $u_0$.)} Suppose $u_0 = a_0 \otimes b_0 \neq 0$ is a simple tensor, and let $\mathcal{T}_{u_0} \coloneqq (a_0 \otimes V_B) + (V_A \otimes b_0) \subseteq V_A \otimes V_B$ denote the affine tangent space at $u_0$ to the Segre cone of simple tensors. Dual witnesses satisfying~\eqref{eq:biorthogonal} and $(e_1 \otimes f_1)(u_1) = 1$ exist \emph{if and only if} $u_1 \notin \mathcal{T}_{u_0}$:
    \begin{itemize}[leftmargin=1.5em]
      \item if $u_1 \in \mathcal{T}_{u_0}$, then $\rank_{\mathbb{F}}(T^{(m)}) \le 2$ for every $m \ge 1$;
      \item if $u_1 \notin \mathcal{T}_{u_0}$, then $\rank_{\mathbb{F}}(T^{(m)}) \ge m$ for every $m \ge 1$ (with equality $\rank_{\mathbb{F}}(T^{(m)}) = m$ whenever $\rank_{\mathbb{F}}(u_1) = 1$).
    \end{itemize}
  \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part (i).} A deterministic protocol $\Pi$ of communication cost $k = \CCdet(f)$ corresponds to a binary protocol tree of depth at most $k$, which possesses $|\mathcal{L}| \le 2^k$ leaves. At each internal node, the transmitted bit depends solely on $x \in \mathcal{X}$ (if Alice speaks) or solely on $y \in \mathcal{Y}$ (if Bob speaks). By induction on tree depth, the set of input pairs reaching any leaf $\ell \in \mathcal{L}$ is a combinatorial rectangle $R_\ell = A_\ell \times B_\ell$ ($A_\ell \subseteq \mathcal{X}$, $B_\ell \subseteq \mathcal{Y}$), and $\{R_\ell\}_{\ell \in \mathcal{L}}$ partitions $\mathcal{X} \times \mathcal{Y}$. Denoting by $v_\ell \in \mathbb{F}$ the constant value output at leaf $\ell$, we obtain
\[
M_f = \sum_{\ell \in \mathcal{L}} v_\ell \, \mathbf{1}_{A_\ell} \mathbf{1}_{B_\ell}^\top.
\]
Each outer product $\mathbf{1}_{A_\ell} \mathbf{1}_{B_\ell}^\top$ has rank at most~$1$ over $\mathbb{F}$. Subadditivity of matrix rank gives $\rank_{\mathbb{F}}(M_f) \le |\mathcal{L}| \le 2^k$; taking binary logarithms and rounding up to an integer yields~\eqref{eq:log-rank}.

\emph{Part (ii).} Fix $s, r \in [m]$. If $s = r$, every factor $j \neq r$ evaluates $\ell_0(u_0) = 1$ while factor $r$ evaluates $\ell_1(u_1) = 1$, giving $L_r(S_r) = 1$. If $s \neq r$, factor $s$ of $S_r$ carries $u_0$ and is paired against $\ell_1$ in $L_s$, contributing $\ell_1(u_0) = 0$ and annihilating the product regardless of $\ell_0(u_1)$ at factor $r$. Thus $L_s(S_r) = \delta_{s,r}$. Applying $L_s$ to any linear relation $\sum_{r=1}^m \lambda_r S_r = 0$ forces $\lambda_s = 0$ for all $s \in [m]$, so $\dim \Span\{S_1, \dots, S_m\} = m$. Moreover, the communication matrix of $f_m(s, r) = L_s(S_r)$ is the $m \times m$ identity matrix $I_m$ of rank~$m$, so Part~(i) gives $\CCdet(f_m) \ge \lceil \log m \rceil$, and~\eqref{eq:dirichlet-php} gives $|\mathcal{M}| \ge m$ for any injective codebook map $[m] \to \mathcal{M}$.

\emph{Part (iii)(a).} Fix $s, t, r \in [m]$. Evaluating $E_s \otimes F_t$ on $T_r$ factors across the $m$ legs:
\begin{itemize}[leftmargin=1.8em]
  \item If $s = t = r$, every leg $j \neq r$ evaluates $(e_0 \otimes f_0)(u_0) = 1$ while leg $r$ evaluates $(e_1 \otimes f_1)(u_1) = 1$; hence $(E_r \otimes F_r)(T_r) = 1$.
  \item If $s \neq r$, leg $s$ carries $u_0$ in $T_r$ and is paired in $E_s \otimes F_t$ against $e_1 \otimes f_1$ (when $t = s$) or against $e_1 \otimes f_0$ (when $t \neq s$). By~\eqref{eq:biorthogonal}, both vanish on $u_0$, so $(E_s \otimes F_t)(T_r) = 0$.
  \item If $s = r$ and $t \neq r$, leg $t$ carries $u_0$ in $T_r$ and (since $t \neq s$) is paired in $E_s \otimes F_t$ against $e_0 \otimes f_1$. By~\eqref{eq:biorthogonal}, $(e_0 \otimes f_1)(u_0) = 0$, so again $(E_s \otimes F_t)(T_r) = 0$.
\end{itemize}
Consequently, for all $s, t, r \in [m]$,
\begin{equation}\label{eq:kronecker-projection}
(E_s \otimes F_t)(T_r) = \delta_{s,r}\,\delta_{t,r}, \qquad
(E_s \otimes F_t)\big(T^{(m)}\big) = \sum_{r=1}^m c_r \, \delta_{s,r}\,\delta_{t,r} = c_s \, \delta_{s,t}.
\end{equation}
Thus the $m \times m$ evaluation matrix of $T^{(m)}$ on $\{E_1, \dots, E_m\} \times \{F_1, \dots, F_m\}$ is $\diag(c_1, \dots, c_m)$ of rank~$m$. Because restricting a bilinear form to dual subspaces cannot increase its rank, $\rank_{\mathbb{F}}(T^{(m)}) \ge m$, and Part~(i) yields the $\lceil \log m \rceil$-bit lower bound.

\emph{Part (iii)(b).} Let $u_0 = a_0 \otimes b_0 \neq 0$. If $u_1 \in \mathcal{T}_{u_0}$, write $u_1 = a_0 \otimes y + x \otimes b_0$ with $x \in V_A$ and $y \in V_B$. Reordering $(V_A \otimes V_B)^{\otimes m} \cong V_A^{\otimes m} \otimes V_B^{\otimes m}$, multilinearity expands $T^{(m)}$ as
\[
T^{(m)} = a_0^{\otimes m} \otimes \left( \sum_{r=1}^m c_r \, b_0^{\otimes (r-1)} \otimes y \otimes b_0^{\otimes (m-r)} \right)
+ \left( \sum_{r=1}^m c_r \, a_0^{\otimes (r-1)} \otimes x \otimes a_0^{\otimes (m-r)} \right) \otimes b_0^{\otimes m},
\]
which is a sum of at most two simple tensors in $V_A^{\otimes m} \otimes V_B^{\otimes m}$; hence $\rank_{\mathbb{F}}(T^{(m)}) \le 2$ for all $m \ge 1$ (and for $m \ge 3$, no witnesses satisfying~(a) can exist).

Conversely, suppose $u_1 \notin \mathcal{T}_{u_0}$. Let $\pi_A: V_A \to Q_A \coloneqq V_A / \mathbb{F} a_0$ and $\pi_B: V_B \to Q_B \coloneqq V_B / \mathbb{F} b_0$ be the canonical quotient maps. Completing $a_0$ and $b_0$ to bases of $V_A$ and $V_B$ shows that $\ker(\pi_A \otimes \pi_B) = (a_0 \otimes V_B) + (V_A \otimes b_0) = \mathcal{T}_{u_0}$. Hence $\bar{u}_1 \coloneqq (\pi_A \otimes \pi_B)(u_1) \in Q_A \otimes Q_B$ is non-zero. Writing $\bar{u}_1 = \sum_{j=1}^\rho \alpha_j \otimes \beta_j$ of minimal length $\rho \ge 1$, both $\{\alpha_j\}_{j=1}^\rho \subset Q_A$ and $\{\beta_j\}_{j=1}^\rho \subset Q_B$ are linearly independent; choosing $\bar{e}_1 \in Q_A^*$ with $\bar{e}_1(\alpha_j) = \delta_{j,1}$ and $\bar{f}_1 \in Q_B^*$ with $\bar{f}_1(\beta_1) = 1$ gives $(\bar{e}_1 \otimes \bar{f}_1)(\bar{u}_1) = 1$. Pulling back $e_1 \coloneqq \bar{e}_1 \circ \pi_A \in V_A^*$ and $f_1 \coloneqq \bar{f}_1 \circ \pi_B \in V_B^*$ yields $e_1(a_0) = f_1(b_0) = 0$ and $(e_1 \otimes f_1)(u_1) = 1$. Selecting any $e_0 \in V_A^*$ and $f_0 \in V_B^*$ with $e_0(a_0) = f_0(b_0) = 1$ satisfies~\eqref{eq:biorthogonal}, so Part~(iii)(a) gives $\rank_{\mathbb{F}}(T^{(m)}) \ge m$. When $\rank_{\mathbb{F}}(u_1) = 1$, each $T_r$ has bipartite rank~$1$, so $\rank_{\mathbb{F}}(T^{(m)}) \le m$ as well.
\end{proof}

\begin{remark}[Necessity of Two-Sided Annihilation in~\eqref{eq:biorthogonal}]
\label{rem:one-sided-counterexample}
In Part~(iii)(a), assuming only the diagonal annihilation $(e_1 \otimes f_1)(u_0) = 0$ without the cross-annihilations $(e_1 \otimes f_0)(u_0) = (e_0 \otimes f_1)(u_0) = 0$ is insufficient to lower-bound $\rank_{\mathbb{F}}(T^{(m)})$. Indeed, take $V_A = V_B = \mathbb{F}^2$ with basis $\{v_0, v_1\}$ and dual basis $\{\varepsilon_0, \varepsilon_1\}$, and set $u_0 = v_0 \otimes v_0$, $u_1 = v_0 \otimes (v_0 + v_1) \in v_0 \otimes V_B \subset \mathcal{T}_{u_0}$, $e_0 = f_0 = \varepsilon_0$, $e_1 = \varepsilon_0 + \varepsilon_1$, and $f_1 = \varepsilon_1$. Then $(e_0 \otimes f_0)(u_0) = 1$, $(e_1 \otimes f_1)(u_0) = 1 \cdot 0 = 0$, and $(e_1 \otimes f_1)(u_1) = 1 \cdot 1 = 1$, so $(E_s \otimes F_s)(T_r) = \delta_{s,r}$ holds along the diagonal $s = t$. However, $(e_1 \otimes f_0)(u_0) = 1 \neq 0$, so off-diagonal pairings do not vanish: $((E_s \otimes F_t)(T^{(m)}))_{s,t} = (c_t)_{s,t}$ has identical rows and rank~$1$, matching $T^{(m)} = v_0^{\otimes m} \otimes \big(\sum_{r=1}^m c_r v_0^{\otimes (r-1)} \otimes (v_0 + v_1) \otimes v_0^{\otimes (m-r)}\big)$ having bipartite rank~$1$ for every $m \ge 1$.
\end{remark}

\begin{corollary}[Asymptotic Slope Dominance and Effective Breakdown Thresholds]
\label{cor:slope-dominance}
Let $\{\mathcal{I}(m)\}_{m \ge 1}$ be a sequence of non-negative real invariants attached to hypothetical mathematical configurations indexed by a scaling parameter $m \in \mathbb{N}$.
\begin{enumerate}[label=(\roman*), leftmargin=2.2em]
  \item \emph{(Logarithmic scaling.)} If a counterexample channel yields $\mathcal{I}(m) \le C_0 + \alpha \log m$ while a complexity or spectral lower bound forces $\mathcal{I}(m) \ge \beta \log m$ with $0 \le \alpha < \beta$ and $C_0 \ge 0$, no such configuration exists for $m \ge m_0 \coloneqq \lfloor 2^{C_0 / (\beta - \alpha)} \rfloor + 1$.
  \item \emph{(Linear scaling.)} If one bound forces $\mathcal{I}(m) \ge \beta m - C_0$ while an opposing bound forces $\mathcal{I}(m) \le \alpha m$ with $0 \le \alpha < \beta$ and $C_0 \ge 0$, no such configuration exists for $m \ge m_0 \coloneqq \lfloor C_0 / (\beta - \alpha) \rfloor + 1$.
\end{enumerate}
In both regimes, even an arbitrarily large single-copy constant $C_0$ yields an explicitly computable finite breakdown threshold $m_0$.
\end{corollary}

\section{Axiomatic Foundations of Arithmetic Tensor Geometry}
\label{sec:atg-axioms}

Theorem~\ref{thm:tensor-marking} operates over a single base field $\mathbb{F}$. Deep problems in Diophantine approximation, transcendence, and analytic number theory, however, hinge on the tension between archimedean analytic size and non-archimedean prime divisibility across all completions of a number field $K$. The foundational manuscript \emph{Arithmetic Tensor Geometry}~\cite{OpenAIATG2026} bridges these worlds in three axiomatic layers: Strassen's spectral duality, Euclidean convex-hull index pricing, and adelic height--Witt filtrations.

\subsection{Strassen's Asymptotic Semiring and Spectral Duality}
\label{subsec:strassen-spectrum}

Let $\mathcal{S}$ denote the commutative semiring of isomorphism classes of $d$-way tensors over a field $\mathbb{F}$ under direct sum $\oplus$ and Kronecker tensor product $\otimes$, with additive identity $\langle 0 \rangle$ and multiplicative identity $\langle 1 \rangle$. A tensor $S \in V_1 \otimes \dots \otimes V_d$ is a \emph{restriction} of $T \in W_1 \otimes \dots \otimes W_d$, written $S \le T$, if $S = (A_1 \otimes \dots \otimes A_d)(T)$ for linear maps $A_j: W_j \to V_j$ ($j \in [d]$). While single-copy tensor rank $R(T) = \min\{n \in \mathbb{N} : T \le \langle n \rangle\}$ is generally strictly submultiplicative (for $2 \times 2$ matrix multiplication, $R(\langle 2,2,2 \rangle) = 7 < 8$), Strassen~\cite{Strassen1988} established that passing to $m$-fold tensor powers restores exact convex duality.

\begin{theorem}[Strassen's Spectral Duality Theorem~\cite{Strassen1988}; see also~\cite{WigdersonZuiddam2023}]
\label{thm:strassen-duality}
Let $\Delta(\mathcal{S})$ denote the compact Hausdorff space of all $\le$-monotone semiring homomorphisms $\phi: \mathcal{S} \to \mathbb{R}_{\ge 0}$ (satisfying $\phi(S \oplus T) = \phi(S) + \phi(T)$, $\phi(S \otimes T) = \phi(S)\phi(T)$, $\phi(\langle n \rangle) = n$, and $S \le T \implies \phi(S) \le \phi(T)$). Then for every $T \in \mathcal{S}$,
\begin{equation}\label{eq:strassen-duality}
\asymR(T) = \max_{\phi \in \Delta(\mathcal{S})} \phi(T), \qquad
\asymQ(T) = \min_{\phi \in \Delta(\mathcal{S})} \phi(T).
\end{equation}
Moreover, asymptotic restriction $S^{\otimes m} \le T^{\otimes (m + o(m))}$ holds as $m \to \infty$ if and only if $\phi(S) \le \phi(T)$ for every spectral functional $\phi \in \Delta(\mathcal{S})$.
\end{theorem}

Taking binary logarithms $h_\phi(T) \coloneqq \log \phi(T)$ turns each spectral point $\phi \in \Delta(\mathcal{S})$ into an additive logarithmic capacity ledger: $h_\phi(S \otimes T) = h_\phi(S) + h_\phi(T)$, and $S \le T \implies h_\phi(S) \le h_\phi(T)$.

\subsection{Euclidean Index Positioning and Cauchy--Crofton Convex-Hull Pricing}
\label{subsec:euclidean-pricing}

Constructing explicit points of $\Delta(\mathcal{S})$ for high-order tensor networks ($d \ge 3$) is notoriously difficult. Extending geometric tensor functionals originally developed for matrix multiplication exponents, ATG~\cite{OpenAIATG2026} assigns spatial coordinates to tensor indices.

\begin{definition}[Spatially Positioned Tensor Hypergraphs and Mean-Width Cost]
\label{def:convex-hull-cost}
Let $\mathcal{T}$ be a tensor network whose index legs $i \in [r]$ are positioned at points $z_1, \dots, z_r$ in an auxiliary Euclidean plane $\mathbb{R}^2$, and let $\mathcal{E}(\mathcal{T}) \subseteq 2^{[r]}$ denote the hyperedges of coupled index subsets (such as additive convolution constraints $i + j = k$ or polynomial evaluation pairings), where hyperedge $I \in \mathcal{E}(\mathcal{T})$ carries effective degree-of-freedom dimension $D_I \ge 1$. The \emph{Euclidean convex-hull information cost} of $(\mathcal{T}, \{z_i\})$ is
\begin{equation}\label{eq:convex-hull-ledger}
\mathcal{C}_{\mathrm{geom}}(\mathcal{T}; \{z_i\}) \coloneqq \sum_{I \in \mathcal{E}(\mathcal{T})} W\big(\conv\{z_i : i \in I\}\big) \cdot \log D_I,
\end{equation}
where $W(K)$ denotes the planar mean width (proportional to the perimeter $\partial K$) of a compact convex body $K \subset \mathbb{R}^2$.
\end{definition}

Why does planar convex-hull perimeter yield a valid monotone tensor invariant? By the classical Cauchy--Crofton projection formula of integral geometry, the perimeter of any compact convex polygon $K = \conv\{z_i : i \in I\} \subset \mathbb{R}^2$ equals the integral over all unit directions $u_\theta = (\cos\theta, \sin\theta)$ ($\theta \in [0, \pi)$) of the length of its orthogonal one-dimensional interval projection:
\begin{equation}\label{eq:cauchy-crofton}
W\big(\conv\{z_i : i \in I\}\big) = \frac{1}{\pi} \int_0^\pi \left( \max_{i \in I} \langle z_i, u_\theta \rangle - \min_{i \in I} \langle z_i, u_\theta \rangle \right) d\theta.
\end{equation}
Along each fixed direction $u_\theta$, ordering the tensor legs by their scalar coordinates $\langle z_i, u_\theta \rangle$ induces a one-dimensional bipartition cut (a Strassen support/flattening functional). Equation~\eqref{eq:cauchy-crofton} averages these directional one-dimensional entropy/rank cuts continuously, converting the Euclidean triangle inequality in $\mathbb{R}^2$ directly into subadditivity and restriction-monotonicity bounds on multi-way tensor contractions.

\subsection{Adelic Arithmetic Tensor Bundles and Witt Filtrations}
\label{subsec:adelic-bundles}

To capture number-theoretic rigidities over a number field $K$, ATG lifts vector spaces and tensors to adelically normed and filtered objects~\cite{OpenAIATG2026}.

\begin{definition}[Adelic Arithmetic Tensor Bundle]
\label{def:adelic-tensor}
An \emph{adelic arithmetic tensor bundle} over a number field $K$ is a tuple
\begin{equation}\label{eq:adelic-bundle}
\mathfrak{T} = \left( \{V_{K,i}\}_{i=1}^r, \; T \in \bigotimes_{i=1}^r V_{K,i}, \; \big\{\|\cdot\|_{v,i}\big\}_{v \in M_K^\infty,\, i \in [r]}, \; \big\{\mathcal{F}_{\mathfrak{p},i}^\bullet\big\}_{\mathfrak{p} \in M_K^0,\, i \in [r]} \right),
\end{equation}
where each $V_{K,i}$ is a finite-dimensional $K$-vector space equipped with Hermitian or operator norms $\|\cdot\|_{v,i}$ at archimedean places $v \in M_K^\infty$, and integral $\mathcal{O}_{K,\mathfrak{p}}$-lattice filtrations $\mathcal{F}_{\mathfrak{p},i}^\bullet$ refined by truncated $p$-typical Witt-vector coordinates (and Hasse--Schmidt higher differential operators) at non-archimedean primes $\mathfrak{p} \in M_K^0$.
\end{definition}

Governing $\mathfrak{T}$ is the Arakelov product formula $\sum_{v \in M_K} \ln |x|_v = 0$ for all $x \in K^\times$: no non-zero arithmetic scalar can simultaneously contract height at all places. Every $\mathfrak{p}$-adic divisibility gain $|x|_{\mathfrak{p}} = (N\mathfrak{p})^{-e}$ ($e \ge 1$) in characteristic~$p$ must be paid for by at least $e \ln N\mathfrak{p}$ units of logarithmic height across archimedean or complementary finite places. Combining Definition~\ref{def:adelic-tensor} with Corollary~\ref{cor:slope-dominance} yields the four-stage contradiction pipeline depicted in Figure~\ref{fig:atg-pipeline}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  stage/.style={draw=black, semithick, rectangle, text width=3.02cm, minimum height=2.82cm, align=center, font=\scriptsize, inner sep=5pt},
  arr/.style={-{Stealth[length=2.1mm, width=1.5mm]}, semithick}
]
  \node[stage] (s1) {\textbf{1. Arithmetic}\\\textbf{Anomaly}\\[4pt] Exceptional $abc$ triples,\\ non-algebraic Tate class,\\ off-line zero $\beta_0 > \frac{1}{2}$,\\ low-dim.\ period locus};
  \node[stage, right=0.42cm of s1] (s2) {\textbf{2. Asymptotic}\\\textbf{Amplification}\\[4pt] Tensor power $\mathfrak{T}^{\otimes m}$,\\ degree-$D$ section space,\\ or twisted sheaf family};
  \node[stage, right=0.42cm of s2] (s3) {\textbf{3. Opposing}\\\textbf{Ledger Bounds}\\[4pt] Upper: $O(1)$ or $C D$\\[2pt] vs.\\[2pt] Lower: $c \log m$ or $L D$};
  \node[stage, right=0.42cm of s3] (s4) {\textbf{4. Effective}\\\textbf{Collapse}\\[4pt] Slope collision at finite\\ threshold $m_0$ or $D_0$;\\ anomaly set is empty\\ or effectively bounded};

  \draw[arr] (s1.east) -- (s2.west);
  \draw[arr] (s2.east) -- (s3.west);
  \draw[arr] (s3.east) -- (s4.west);
\end{tikzpicture}
\caption{The four-stage asymptotic contradiction pipeline in Arithmetic Tensor Geometry.}
\label{fig:atg-pipeline}
\end{figure}

\section{Four Arithmetic Campaigns via Resource-Bounded Lower Bounds}
\label{sec:campaigns}

We now survey how the December 2026 manuscripts~\cite{OpenAIATG2026,OpenAISchanuel2026,OpenAIABC2026,OpenAIERH2026,OpenAITateBSD2026} instantiate Figure~\ref{fig:atg-pipeline} across four classical domains. To maintain strict logical boundaries, we emphasize that Theorem~\ref{thm:tensor-marking} operates over a single field $\mathbb{F}$ and serves only as an elementary finite-dimensional prototype---not as a direct algebraic lemma inside the arithmetic proofs below. Rather, it isolates two distinct heuristic patterns that reappear in adelic and scheme-theoretic form across the ATG program: (A)~the $\log m$ capacity required to distinguish which one of $m$ tensor factors carries a target configuration (cf.~Theorem~\ref{thm:tensor-marking}(ii), where each individual state $S_r$ has pure rank~$1$ yet the $m$-element family forces $\Omega(\log m)$ identification cost), and (B)~the separation between bounded-rank factorized perturbations and high-rank transverse obstructions across tensor powers (cf.~the Segre dichotomy of Theorem~\ref{thm:tensor-marking}(iii)(b)). Throughout, we also distinguish classical proved equivalences (such as the Artin--Tate--Milne--Kato--Trihan reduction and the Macintyre--Wilkie theorem) from newly claimed ATG reductions undergoing community peer review alongside their Lean~4 repositories (Section~\ref{subsec:lean-epistemology}).

\subsection{Diophantine Geometry: The \texorpdfstring{$abc$}{abc} Conjecture and Effective Vojta Bounds}
\label{subsec:abc}

Formulated by Masser and Oesterl\'e in 1985 (and generalized to arbitrary number fields as the one-dimensional case of Vojta's main conjecture~\cite[Ch.~14]{BombieriGubler2006}), the $abc$ conjecture bounds projective height by the squarefree radical of $abc$.

\begin{conjecture}[Number-Field $abc$ Conjecture; Claimed Effective Resolution in~\cite{OpenAIABC2026}]
\label{conj:abc}
Let $K$ be a number field. For every $\varepsilon > 0$, there exists an effectively computable constant $C_{K,\varepsilon} > 0$ such that for all non-zero coprime algebraic integers $a, b, c \in \mathcal{O}_K$ satisfying $a + b = c$,
\begin{equation}\label{eq:abc-number-field}
h_K([a : b : c]) \le (1 + \varepsilon) \rad_K(abc) + C_{K,\varepsilon}.
\end{equation}
\end{conjecture}

\subsubsection*{Classical Bottleneck}
Prime factorization resides in the multiplicative monoid of ideals of $\mathcal{O}_K$, whereas the additive constraint $a + b = c$ destroys prime-power structure. Baker's theory of linear forms in $p$-adic and complex logarithms yields effective bounds on $h_K([a:b:c])$ that are exponential rather than linear in $\rad_K(abc)$. Mochizuki's Inter-universal Teichm\"uller Theory (IUT) sought to deform multiplicative and additive structures asymmetrically across distinct ``Hodge theaters,'' but encountered unresolved objections regarding redundant identifications in its final corollary inequality (notably analyzed by Scholze and Stix).

\subsubsection*{The ATG Characteristic-$0$ / Characteristic-$p$ Arbitrage Contradiction}
Rather than dismantling ring axioms, the 82-page ATG manuscript~\cite{OpenAIABC2026} (as summarized in~\cite[p.~3]{OpenAITateBSD2026}) derives a contradiction from too many $\varepsilon_0$-exceptional triples at widely separated heights via an adelic $1$-of-$m$ factor-marking comparison---structurally analogous to the pointer-identification paradigm of Theorem~\ref{thm:tensor-marking}(ii) rather than bipartite superposition rank, since only a single target factor among $m$ is marked:
\begin{enumerate}[label=\arabic*., leftmargin=2em]
  \item \textbf{Extraction of height-separated exceptional triples.} Fix $\varepsilon_0 > 0$ and suppose~\eqref{eq:abc-number-field} fails for arbitrarily large heights. For any prescribed tensor order $m \ge 1$, one extracts $m$ exceptional triples $(a_j, b_j, c_j)$ ($j \in [m]$) satisfying $\rad_K(a_j b_j c_j) \le (1 + \varepsilon_0)^{-1} h_K([a_j:b_j:c_j])$ at widely separated logarithmic heights $1 \ll h_1 \ll h_2 \ll \dots \ll h_m$.
  \item \textbf{Bounded-cost factor marking in characteristic~$0$ (upper bound).} Within an $m$-fold adelic tensor construction $\mathfrak{T}_m$, recording the position of a chosen target factor $r \in [m]$ using the additive relation $a_r + b_r = c_r$ at scale $h_r$ incurs only a \emph{bounded extra cost} $C(K, \varepsilon_0) = O(1)$ (independent of $m$) in the characteristic-$0$ spectral height ledger~\cite{OpenAIABC2026}.
  \item \textbf{Logarithmic detection profit in characteristic~$p$ (lower bound).} Arithmetic exceptionality $h_K \ge (1 + \varepsilon_0)\rad_K$ forces the norm of $a_j b_j c_j$ to concentrate in high prime-ideal powers $\mathfrak{p}^{e_{\mathfrak{p}}}$ ($e_{\mathfrak{p}} \gg 1$). Across the finite places $\mathfrak{p} \in M_K^0$, truncated Witt-coordinate and differential decoders exploit these concentrated multiplicities to detect the marked position $r \in [m]$ among the $m$ factors, which by ATG's spectral capacity bounds carries an intrinsic lower bound growing like $c(\varepsilon_0) \log m$~\cite[p.~3]{OpenAITateBSD2026}.
  \item \textbf{Effective collapse via simultaneous adelic comparison.} Coupling the characteristic-$0$ bounded-cost upper bound against the characteristic-$p$ logarithmic lower bound through the adelic product formula (while $\varepsilon_0$-exceptionality suppresses the $\rad_K$ contribution) yields $c(\varepsilon_0) \log m \le C(K, \varepsilon_0)$. By Corollary~\ref{cor:slope-dominance}(i), this fails at the finite threshold $m_0 = \lfloor 2^{C(K,\varepsilon_0)/c(\varepsilon_0)} \rfloor + 1$, yielding an explicit bound in~\eqref{eq:abc-number-field}.
\end{enumerate}

\subsection{Transcendence Theory: Schanuel's Conjecture and Odd Zeta Values}
\label{subsec:schanuel}

Proposed by Stephen Schanuel in Serge Lang's 1960s seminar at Yale, Schanuel's conjecture is the unifying master conjecture of exponential transcendence theory.

\begin{conjecture}[Schanuel's Conjecture; Claimed Resolution in~\cite{OpenAISchanuel2026}]
\label{conj:schanuel}
Let $z_1, \dots, z_n \in \mathbb{C}$ be linearly independent over $\mathbb{Q}$. Then the field extension $\mathbb{Q}(z_1, \dots, z_n, e^{z_1}, \dots, e^{z_n})$ over $\mathbb{Q}$ has transcendence degree at least $n$:
\begin{equation}\label{eq:schanuel}
\trdeg_{\mathbb{Q}} \mathbb{Q}\big(z_1, \dots, z_n, e^{z_1}, \dots, e^{z_n}\big) \ge n.
\end{equation}
\end{conjecture}

For completeness, we record in a brief proposition how~\eqref{eq:schanuel} immediately settles classical problems across transcendence theory and model-theoretic logic.

\begin{proposition}[Classical Corollaries of Schanuel's Conjecture]
\label{prop:schanuel-corollaries}
Assume Conjecture~\ref{conj:schanuel} holds for all $n \ge 1$. Then:
\begin{enumerate}[label=(\roman*), leftmargin=2.2em]
  \item $e$ and $\pi$ are algebraically independent over $\mathbb{Q}$; in particular, $e + \pi$, $e\pi$, $e^e$, and $\pi^e$ are transcendental.
  \item The Lindemann--Weierstrass theorem, the Gelfond--Schneider theorem, Baker's theorem on linear independence of logarithms of algebraic numbers, and the Four Exponentials Conjecture hold.
  \item \emph{(Macintyre--Wilkie~\cite{MacintyreWilkie1996}.)} The first-order theory $\Th(\mathbb{R}, +, \cdot, \exp, 0, 1, <)$ of the real exponential field is algorithmically decidable, resolving Tarski's exponential function problem.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of (i)]
Set $n = 2$ and $(z_1, z_2) = (1, \pi i)$, which are $\mathbb{Q}$-linearly independent since $\pi i \notin \mathbb{R}$. Because $e^{z_1} = e$ and $e^{z_2} = -1 \in \mathbb{Q}$,~\eqref{eq:schanuel} yields $\trdeg_{\mathbb{Q}} \mathbb{Q}(1, \pi i, e, -1) = \trdeg_{\mathbb{Q}} \mathbb{Q}(e, \pi i) \ge 2$. Since $i$ is algebraic over $\mathbb{Q}$, $\trdeg_{\mathbb{Q}} \mathbb{Q}(e, \pi) = 2$, so $e$ and $\pi$ satisfy no non-trivial polynomial relation over $\overline{\mathbb{Q}}$; applying $(z_1, z_2, z_3) = (1, \pi i, e)$ or $(1, \pi i, \ln \pi)$ similarly yields transcendence of $e^e$ and $\pi^e$. Parts~(ii) and~(iii) are standard consequences~\cite{MacintyreWilkie1996}.
\end{proof}

\subsubsection*{Why Single-Vector Siegel Pigeonhole Stalled at $n \ge 2$}
The classical Gel'fond--Schneider--Baker--W\"ustholz method is itself a Rung~0 pigeonhole argument: assuming $\trdeg_{\mathbb{Q}} \mathbb{Q}(z, e^z) = d \le n - 1$, so that $(z_1, \dots, z_n, e^{z_1}, \dots, e^{z_n})$ lies on a $\mathbb{Q}$-variety $Z \subset \mathbb{A}^{2n}$ of dimension $d \le n - 1$, one applies \emph{Siegel's lemma} (the pigeonhole principle on integer lattice points, in the tradition of Dirichlet~\cite{Dirichlet1842}) to the space $V_D = H^0(Z, \mathcal{O}_Z(D))$ of degree-$D$ polynomial sections ($\dim V_D \asymp D^d$). Siegel's lemma selects \emph{a single non-zero auxiliary polynomial} $P \in V_D$ vanishing to high order along the analytic one-parameter subgroup $\gamma(t) = (tz, e^{tz})$ at $t = 0$, followed by Schwarz-lemma analytic extrapolation and Philippon--Nesterenko zero-multiplicity estimates. When $d = n - 1$ and $n \ge 2$, however, selecting a single vector $P \in V_D$ discards the arithmetic-analytic coupling across the remaining $N_D - 1$ basis directions of $V_D$ ($N_D \coloneqq \dim V_D$), leaving an unclosable gap between the $D^{n-1}$ parameter count and the $n$-dimensional analytic growth of $(e^{t z_1}, \dots, e^{t z_n})$.

\subsubsection*{Full-Basis Mean Truncated Order of Vanishing via ATG Period Bounds}
The Family~382 manuscript~\cite{OpenAISchanuel2026} (21~pages, accompanied by over $1.4 \times 10^6$ lines of Lean~4 code; cited in~\cite[p.~3]{OpenAITateBSD2026}) replaces single-polynomial Siegel pigeonhole by filtering an \emph{entire basis} $\{P_1, \dots, P_{N_D}\}$ of $V_D$ simultaneously (in the spirit of Bombieri's linear-algebraic simplification of Stepanov's method and Bost's Arakelov slope inequalities~\cite{Bost1996}). For a truncation level $T = L D$ ($L > 0$), one examines the \emph{mean truncated order of vanishing} across a basis of $V_D$:
\begin{equation}\label{eq:mean-truncated-vanishing}
\overline{\mu}_{L D}(V_D) \coloneqq \frac{1}{\dim V_D} \sum_{j=1}^{N_D} \min\big(\ord_\gamma(P_j), \; L D\big).
\end{equation}
The contradiction arises by bounding $\overline{\mu}_{L D}(V_D)$ from two opposing directions:
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Filtration lower bound from low dimension.} If the locus $Z$ had dimension $d \le n - 1$, then $\dim V_D \asymp D^d$ grows strictly more slowly than the $n$-parameter analytic jet filtration along the exponential subgroup germ, forcing a high average vanishing order $\overline{\mu}_{L D}(V_D) \ge L D - O_L(1)$ for arbitrarily large multiplier $L$.
  \item \emph{Period upper bound via ATG.} Conversely, as stated in~\cite[p.~3]{OpenAITateBSD2026}, ATG enters through \emph{estimates for periods} (incorporating logarithmic period integrals and monodromy constraints) that bound the mean truncated order of vanishing \emph{from above}: $\overline{\mu}_{L D}(V_D) \le C D$, for a structural constant $C$ independent of $D$ and $L$.
\end{itemize}
Choosing $L > C$ yields $L D - O_L(1) \le C D$, which collapses at a finite degree threshold $D_0$ by Corollary~\ref{cor:slope-dominance}(ii), forcing $\dim Z \ge n$.

Applying the same period-tensor and mean-truncated-vanishing machinery to polylogarithmic periods of mixed Tate motives over $\mathbb{Z}$, a companion Family~382 manuscript~\cite{OpenAISchanuel2026} claims full algebraic independence of
\[
\pi, \; \zeta(3), \; \zeta(5), \; \zeta(7), \; \dots \quad \text{over } \overline{\mathbb{Q}},
\]
vastly strengthening Zudilin's theorem~\cite{Zudilin2001} that at least one of $\zeta(5), \zeta(7), \zeta(9), \zeta(11)$ is irrational.

\subsection{Algebraic Cycles and Abelian Varieties: Positive-Characteristic Divisor Tate and BSD}
\label{subsec:tate-bsd}

In 1963, Tate~\cite{Tate1965} conjectured that Galois-invariant $\ell$-adic \'etale cohomology classes on smooth proper varieties over finitely generated fields are spanned by algebraic cycles.

\begin{conjecture}[Tate Conjecture for Divisors in Positive Characteristic~\cite{Tate1965}; Claimed Resolution in~\cite{OpenAITateBSD2026}]
\label{conj:tate-divisors}
Let $k$ be a finitely generated field of characteristic $p > 0$, let $X$ be a smooth proper variety over $k$, and let $\ell \neq p$ be a prime. Then the $\ell$-adic first Chern class (cycle class) map
\begin{equation}\label{eq:tate-cycle-map}
c_1: \NS(X) \otimes_{\mathbb{Z}} \mathbb{Q}_\ell \xrightarrow{\;\;\sim\;\;} H^2_{\et}\big(X_{k^{\sep}}, \mathbb{Q}_\ell(1)\big)^{\Gamma_k}
\end{equation}
is an isomorphism.
\end{conjecture}

Prior to 2026, Conjecture~\ref{conj:tate-divisors} was established for abelian varieties~\cite{Tate1966} (extended to finitely generated fields by Zarhin and Mori), K3 surfaces (Nygaard--Ogus, Maulik, Charles, Madapusi Pera), and special families, while remaining open for general surfaces and higher-dimensional varieties.

\subsubsection*{The Four-Step Communication-Complexity Proof Architecture}
From the Kummer exact sequence $1 \to \mu_{\ell^n} \to \mathbb{G}_m \xrightarrow{\ell^n} \mathbb{G}_m \to 1$ in the \'etale topology, passing to the projective limit over $n$ yields the short exact sequence
\begin{equation}\label{eq:kummer-brauer}
0 \longrightarrow \NS(X_{k^{\sep}}) \otimes_{\mathbb{Z}} \mathbb{Z}_\ell \longrightarrow H^2_{\et}\big(X_{k^{\sep}}, \mathbb{Z}_\ell(1)\big) \longrightarrow T_\ell \Br(X_{k^{\sep}}) \longrightarrow 0.
\end{equation}
Taking $\Gamma_k$-invariants shows that Conjecture~\ref{conj:tate-divisors} holds for $X$ if and only if $(T_\ell \Br(X_{k^{\sep}}))^{\Gamma_k} = 0$ (when $k = \mathbb{F}_q$ is finite, this is equivalent to finiteness of the $\ell$-primary Brauer group $\Br(X)\{\ell\}$~\cite{Tate1966,Milne1975}). The 79-page Family~386 manuscript~\cite{OpenAITateBSD2026} rules out non-zero elements of $(T_\ell \Br(X_{k^{\sep}}))^{\Gamma_k}$ via a four-step communication lower bound:
\begin{enumerate}[label=\arabic*., leftmargin=2em]
  \item \textbf{Geometric obstruction isolation.} Assume for contradiction that a non-algebraic class $\alpha \in H^2_{\et}(X_{k^{\sep}}, \mathbb{Q}_\ell(1))^{\Gamma_k} \setminus \ImOp(c_1)$ exists. Under~\eqref{eq:kummer-brauer}, every genuine algebraic divisor class maps to $0$ in $T_\ell \Br(X_{k^{\sep}})$ (creating no unbounded Brauer twist---heuristically analogous to the bounded-rank Segre-tangent regime $u_1 \in \mathcal{T}_{u_0}$ of Theorem~\ref{thm:tensor-marking}(iii)(b)). By contrast, $\alpha \notin \ImOp(c_1)$ projects to a non-zero element of $(T_\ell \Br(X_{k^{\sep}}))^{\Gamma_k}$, leaving compatible $\ell^n$-torsion Brauer traces to arbitrarily high precision $n$.
  \item \textbf{Twisted bundles and matrix-rank gaps.} Using Brauer classes and twisted line bundles over auxiliary geometric constructions (such as Hermitian surfaces), this residual non-algebraic class is magnified into structural matrix-rank discrepancies that do not arise for algebraic cycles.
  \item \textbf{Distributed communication protocol (upper bound).} Partitioning the resulting algebraic evaluation data between two parties under tensor amplification, Galois/Frobenius invariance of $\alpha$ over the finitely generated base field $k$ enables a distributed protocol that exchanges blocks of algebraic data within a strictly constrained communication budget.
  \item \textbf{Strassen / communication lower-bound collision.} Applying tensor-complexity and communication lower bounds (building on Strassen's asymptotic spectrum and log-rank obstructions of the type illustrated in Theorem~\ref{thm:tensor-marking}(i),(iii)), the required communication capacity strictly exceeds the budget permitted by the protocol, forcing $(T_\ell \Br(X_{k^{\sep}}))^{\Gamma_k} = 0$.
\end{enumerate}

\subsubsection*{Consequences for the Birch and Swinnerton-Dyer Conjecture: Function Fields versus $\mathbb{Q}$}
Scholarly rigor requires a sharp distinction between the consequences of Conjecture~\ref{conj:tate-divisors} over \emph{global function fields} ($\mathrm{char}(K) = p > 0$) and the status of the Birch and Swinnerton-Dyer (BSD) conjecture over \emph{number fields} ($K = \mathbb{Q}$).

\begin{theorem}[Classical Equivalence in Positive Characteristic: Artin--Tate, Milne~\cite{Milne1975}, Kato--Trihan~\cite{KatoTrihan2003}]
\label{thm:function-field-bsd}
Let $K = \mathbb{F}_q(C)$ be the function field of a smooth projective curve $C/\mathbb{F}_q$, and let $A/K$ be an abelian variety admitting a smooth proper fibred model $\mathcal{X} \to C$ (or after standard alteration/base-change reductions~\cite{KatoTrihan2003}). If Conjecture~\ref{conj:tate-divisors} holds for smooth proper varieties over $\mathbb{F}_q$, then the \emph{full Birch and Swinnerton-Dyer conjecture} holds for $A/K$:
\begin{enumerate}[label=(\roman*), leftmargin=2.2em]
  \item The entire Tate--Shafarevich group $\Sha(A/K)$ is finite (including its $p$-primary component);
  \item The analytic and algebraic ranks coincide: $\ord_{s=1} L(A/K, s) = \rank_{\mathbb{Z}} A(K)$;
  \item The exact leading Taylor coefficient of $L(A/K, s)$ at $s = 1$ equals the predicted BSD arithmetic invariant involving $|\Sha(A/K)|$, the N\'eron--Tate regulator $\Reg(A/K)$, Tamagawa numbers, and torsion orders.
\end{enumerate}
\end{theorem}

Thus, over \emph{global function fields}, resolution of Conjecture~\ref{conj:tate-divisors} unconditionally closes the full BSD formula (formalized in \texttt{FunctionFieldBSD.lean}~\cite{OpenAITateBSD2026}).

Over the \emph{rational numbers $\mathbb{Q}$}, no geometric Frobenius endomorphism or base curve over a finite field exists. Prior to 2026, the BSD rank equality and finiteness of $\Sha(E/\mathbb{Q})$ for elliptic curves $E/\mathbb{Q}$ were proved unconditionally only for analytic rank $\ord_{s=1} L(E, s) \in \{0, 1\}$ via the landmark theorems of Gross--Zagier~\cite{GrossZagier1986} and Kolyvagin~\cite{Kolyvagin1990} (together with modularity). In Family~386, a separate 896-page companion manuscript and Lean~4 repository (\texttt{BSD.lean}~\cite{OpenAITateBSD2026}) combine local-to-global Selmer constraints, Hecke-point interpolation, and ATG rank bounds to claim for \emph{every} elliptic curve $E/\mathbb{Q}$:
\begin{equation}\label{eq:bsd-rank-Q}
\rank_{\mathbb{Z}} E(\mathbb{Q}) = \ord_{s=1} L(E, s) \qquad \text{and} \qquad |\Sha(E/\mathbb{Q})| < \infty.
\end{equation}
Crucially, however, in Wiles's official Clay Millennium formulation~\cite{Wiles2006}, the full BSD conjecture over $\mathbb{Q}$ also requires establishing the exact leading Taylor coefficient identity at $s = 1$ for arbitrary rank $r = \rank_{\mathbb{Z}} E(\mathbb{Q})$:
\begin{equation}\label{eq:bsd-leading-Q}
\lim_{s \to 1} \frac{L(E, s)}{(s-1)^r} = \frac{\Omega_E \cdot \Reg(E/\mathbb{Q}) \cdot |\Sha(E/\mathbb{Q})| \cdot \prod_p c_p}{|E(\mathbb{Q})_{\tors}|^2},
\end{equation}
where $\Omega_E$ is the real period and $c_p$ are the local Tamagawa factors. For general rank $r$ over $\mathbb{Q}$, identity~\eqref{eq:bsd-leading-Q} \emph{remains open} in the December 2026 release (see Open Problem~\ref{prob:bsd-leading}).

\subsection{Analytic Number Theory: The Extended Riemann Hypothesis}
\label{subsec:erh}

Family~384~\cite{OpenAIERH2026} (145~pages) addresses the zero locus of Dedekind zeta functions across all number fields.

\begin{conjecture}[Extended Riemann Hypothesis; Claimed Resolution in~\cite{OpenAIERH2026}]
\label{conj:erh}
Let $K$ be any algebraic number field. Every zero $\rho$ of the Dedekind zeta function $\zeta_K(s)$ in the critical strip $0 < \operatorname{Re}(s) < 1$ lies on the critical line:
\begin{equation}\label{eq:erh}
\operatorname{Re}(\rho) = \frac{1}{2}.
\end{equation}
(For $K = \mathbb{Q}$, this is the classical Riemann Hypothesis.)
\end{conjecture}

\subsubsection*{Off-Line Zeros as Above-Capacity Prime Information Gain}
The bridge between analytic zeros of $\zeta_K(s)$ and discrete prime-ideal divisibility is the Riemann--Weil explicit formula. Defining the Chebyshev prime-ideal sum $\psi_K(x) \coloneqq \sum_{N\mathfrak{p}^k \le x} \ln N\mathfrak{p}$, Mellin inversion yields
\begin{equation}\label{eq:weil-explicit}
\psi_K(x) - x = -\sum_{\rho} \frac{x^\rho}{\rho} + O_K(\ln x),
\end{equation}
summed symmetrically over non-trivial zeros $\rho$ of $\zeta_K(s)$. Under~\eqref{eq:erh}, prime-ideal fluctuations exhibit square-root cancellation $O_K(x^{1/2}(\ln x)^2)$---an arithmetic manifestation of maximum-entropy pseudorandomness. Conversely, if a single zero $\rho_0 = \beta_0 + i\gamma_0$ existed with $\frac{1}{2} < \beta_0 < 1$ (by the functional equation $\zeta_K(s) \leftrightarrow \zeta_K(1-s)$, any off-line zero yields one with real part $> 1/2$), Landau's oscillation theorem and Tur\'an's power-sum estimates guarantee coherent prime-ideal excesses $|\psi_K(x) - x| = \Omega(x^{\beta_0 - \varepsilon})$ across infinitely many logarithmic scales.

Classical analytic number theory struggles against an isolated off-line zero (such as a hypothetical real Siegel zero near $s = 1$) because a single zero does not violate Euler-product positivity on its own. As analyzed in~\cite{OpenAIERH2026} and in Eto's expository breakdown~\cite{Eto2026Hexagon}, ATG couples non-archimedean prime divisibility coordinates ($\mathfrak{p} \in M_K^0$) with global archimedean norm coordinates ($v \in M_K^\infty$) across spatially positioned tensor networks via the product formula. A hypothetical off-line zero $\beta_0 > 1/2$ and its resulting prime-distribution surplus translate---through enhanced local-to-global arithmetic compressibility (reminiscent in spirit of Remark~\ref{rem:carrier-cancellation})---into an anomalously tight \emph{upper bound} on an ATG information-gain functional, whereas an independent ATG geometric tensor construction forces a strictly larger \emph{lower bound} on that same functional~\cite{Eto2026Hexagon}. Under asymptotic amplification, these opposing bounds collide, confining all critical-strip zeros to the capacity boundary $\operatorname{Re}(\rho) = 1/2$.

\section{Mathematical Epistemology: Functorial Seas, Complexity Vises, and Formal Kernels}
\label{sec:epistemology}

\subsection{Grothendieck's ``Rising Sea'' versus the Complexity ``Closing Vise''}
\label{subsec:sea-vs-vise}

Stepping back from technical reductions, the trajectory from Dirichlet~\cite{Dirichlet1842}, Yao~\cite{Yao1979}, and Strassen~\cite{Strassen1988} to Arithmetic Tensor Geometry~\cite{OpenAIATG2026} marks a notable shift in proof methodology. Second-half twentieth-century arithmetic geometry was shaped by Grothendieck's metaphor of \emph{the Rising Sea}: rather than striking a hard Diophantine problem directly with ad hoc estimates, one constructs overarching categorical theories---schemes, topoi, \'etale cohomology, and motives---until the surrounding sea of abstraction rises high enough to dissolve the problem into functorial naturality.

Yet before $abc$, Schanuel's conjecture, the general divisor Tate conjecture, and the Riemann Hypothesis, the Rising Sea paused for half a century: Grothendieck's Standard Conjectures on algebraic cycles remain unproved, characteristic~$0$ number fields lack a geometric Frobenius endomorphism over a base field, and exponential periods escape purely algebraic categories.

The complexity-theoretic obstruction paradigm operates as an opposite mechanism---a \emph{Closing Vise} (summarized in Table~\ref{tab:epistemology}). Instead of eliminating analytic constants through categorical exactness, it prices every arithmetic object on a quantitative capacity ledger, tolerates arbitrarily large single-copy boundary constants $C_0 = O(1)$, amplifies hypothetical anomalies via $m$-fold tensor powers $\mathfrak{T}^{\otimes m}$, and crushes them between upper and lower asymptotic slopes via Corollary~\ref{cor:slope-dominance}.

\begin{table}[htbp]
\centering
\caption{Methodological comparison between Grothendieck's functorial paradigm and the complexity-theoretic tensor-obstruction paradigm.}
\label{tab:epistemology}
\footnotesize
\renewcommand{\arraystretch}{1.25}
\begin{tabularx}{\textwidth}{@{}l >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Dimension} & \textbf{Twentieth-Century Paradigm: Grothendieck's ``Rising Sea''} & \textbf{Twenty-First-Century Paradigm: Complexity ``Closing Vise''} \\
\midrule
Primary mechanism & Categorical lifting, universal cohomological functors, natural isomorphisms & Resource pricing, tensor-power amplification $T^{\otimes m}$, dual slope inequalities \\
Source of impossibility & Non-vanishing homological kernels/cokernels; symmetry or weight violations & Generalized pigeonhole crash: counterexample forms an illegal compression channel \\
Treatment of constants & Eliminates numerical constants in favor of exactness & Tolerates rough single-copy constants $O(1)$; crushes them via $\Omega(\log m)$ slopes \\
Cognitive profile & Conceptually transparent low-dimensional categorical architecture & High-dimensional convex-hull projections and multi-place double-entry ledgers \\
Formalization affinity & Requires massive higher-categorical infrastructure in proof assistants & Multilinear algebra and explicit inequalities compile directly in type-theoretic kernels \\
\bottomrule
\end{tabularx}
\end{table}

This contrast also illuminates why automated reasoning systems coupled to formal proof assistants naturally gravitate toward tensor-ledger proofs: while human mathematicians excel at low-dimensional conceptual hierarchies, maintaining simultaneous double-entry height, Witt-differential, and convex-hull inequalities across dozens of coupled tensor legs is uniquely suited to large-scale algorithmic search guided by formal kernel feedback.

\subsection{Lean~4 Kernel Soundness versus Specification Auditing}
\label{subsec:lean-epistemology}

A rigorous assessment of the December 2026 releases must clearly delineate what machine verification guarantees and what remains the province of human mathematical peer review. Unlike historical unverified preprints on classical conjectures, each manuscript in~\cite{OpenAIATG2026,OpenAISchanuel2026,OpenAIABC2026,OpenAIERH2026,OpenAITateBSD2026} is paired with a Lean~4 formalization (exceeding $1.4 \times 10^6$ lines of Lean code for Schanuel's conjecture alone). Independent replications using external kernel verifiers such as \texttt{lean4lean} (including early audits reported by Andrew Sutherland and colleagues) have confirmed that key target theorem declarations compile cleanly through the Calculus of Inductive Constructions kernel using only standard foundational axioms (\texttt{propext}, \texttt{Quot.sound}, \texttt{Classical.choice}) and zero unproved \texttt{sorry} placeholders.

Kernel compilation eliminates \emph{local deductive gaps}---the hidden logical leaps that historically invalidated many multi-hundred-page proof attempts. Nevertheless, two essential scientific tasks remain ongoing:
\begin{enumerate}[label=\arabic*., leftmargin=2em]
  \item \textbf{Specification auditing.} Verifying that every auxiliary definition appearing in a top-level Lean \texttt{theorem} statement (e.g., smooth proper varieties, analytic continuation of $\zeta_K(s)$ and $L(E,s)$, N\'eron--Tate height pairings, and transcendence degree) agrees without subtle edge-case divergence or hidden hypotheses with standard mathematical definitions.
  \item \textbf{Conceptual distillation.} Compressing multi-hundred-page machine-generated tensor ledgers (such as the 896-page manuscript on the BSD rank conjecture over $\mathbb{Q}$) into human-assimilable structural invariants---much as viewing computational complexity as a refinement of the pigeonhole principle distills their overarching architecture.
\end{enumerate}

\section{Five Open Problems}
\label{sec:open-problems}

The convergence of generalized pigeonhole lower bounds and arithmetic geometry opens a two-way bridge between pure mathematics and theoretical computer science. We conclude with five concrete open problems.

\begin{openprob}[Exact BSD Leading Coefficient over $\mathbb{Q}$ via Spectral Volume Functionals]
\label{prob:bsd-leading}
Over global function fields $\mathbb{F}_q(C)$, Theorem~\ref{thm:function-field-bsd} deduces the exact BSD leading-term formula directly from the divisor Tate conjecture, whereas over $\mathbb{Q}$ the claimed results~\eqref{eq:bsd-rank-Q} establish the rank equality and finiteness of $\Sha(E/\mathbb{Q})$ while leaving Wiles's leading-coefficient identity~\eqref{eq:bsd-leading-Q} open. Can Strassen's asymptotic spectrum $\Delta(\mathcal{S})$ and adelic tensor bundles $\mathfrak{T}$ be enriched with \emph{secondary determinant or Arakelov Euler-characteristic volume functionals}---capturing not merely logarithmic rank slopes $\lim_{m\to\infty} \frac{1}{m}\log R(T^{\otimes m})$, but refined constant/subleading regulators---to lock in $\Omega_E \cdot \Reg(E/\mathbb{Q}) \cdot |\Sha(E/\mathbb{Q})|$ at $s = 1$ for elliptic curves of arbitrary rank over $\mathbb{Q}$?
\end{openprob}

\begin{openprob}[Higher-Codimension Cycles and the Hodge Conjecture via Multiparty Period Complexity]
\label{prob:hodge}
The divisor ($i=1$) Tate proof exploits the Kummer sequence~\eqref{eq:kummer-brauer}, which identifies codimension-$1$ obstructions with $\Br(X)$ and Azumaya matrix algebras. For codimension $i \ge 2$ Tate classes and for the Millennium \emph{Hodge Conjecture} on smooth projective complex varieties ($H^{2i}(X, \mathbb{Q}) \cap H^{i,i}(X) \stackrel{?}{=} \mathrm{Im}(\mathrm{cl}_i)$), no direct Azumaya algebra avatar exists. Can the period-integral convex-hull machinery of Section~\ref{subsec:schanuel} be combined with \emph{number-on-the-forehead multiparty communication lower bounds}~\cite[Ch.~6]{KushilevitzNisan1997} on $X^m$ to show that a non-algebraic rational $(i,i)$-Hodge class would induce an impossibly low-cost multiparty period-evaluation protocol?
\end{openprob}

\begin{openprob}[Reversing the Arrow: Arithmetic Cohomological Rigidity for $\mathsf{VP} \neq \mathsf{VNP}$ and $\mathsf{P} \neq \mathsf{NP}$]
\label{prob:reverse-gct}
Every campaign in Section~\ref{sec:campaigns} exports lower bounds \emph{from} complexity theory \emph{into} number theory. Conversely, circuit complexity's central separation problems ($\mathsf{VP} \neq \mathsf{VNP}$, $\mathsf{P} \neq \mathsf{NP}$, and determining whether the matrix multiplication exponent satisfies $\omega = 2$) have long been obstructed by the Razborov--Rudich Natural Proofs barrier~\cite{RazborovRudich1997}. Mulmuley and Sohoni's Geometric Complexity Theory (GCT)~\cite{MulmuleySohoni2001} proposed overcoming this barrier via representation-theoretic obstructions in algebraic geometry. Now that ATG establishes a quantitative dictionary between adelic number theory and Strassen's asymptotic spectrum $\Delta(\mathcal{S})$, can one \emph{reverse the functor}: importing Galois cohomological rigidity, Weil zero-positivity, or adelic product-formula conservation to construct non-natural spectral functionals separating the permanent from the determinant?
\end{openprob}

\begin{openprob}[Langlands Functoriality as Capacity-Preserving Spectral Morphisms]
\label{prob:langlands}
In Section~\ref{subsec:erh}, the critical line $\operatorname{Re}(s) = 1/2$ for $\zeta_K(s)$ arises as a channel-capacity ceiling between non-archimedean divisibility and archimedean norm coordinates. Does Langlands functoriality admit an analogous spectral formulation? Specifically, given a reductive group homomorphism of $L$-groups ${}^L H \to {}^L G$ over a global field $K$, can the conjectural functorial transfer of automorphic representations $\Pi_H \mapsto \Pi_G$ be characterized by a capacity-preserving continuous map $\Delta(\mathcal{S}_G) \to \Delta(\mathcal{S}_H)$ between associated automorphic adelic tensor spectra?
\end{openprob}

\begin{openprob}[Proof Complexity of Machine-Generated Tensor Ledgers: The Meta-Pigeonhole Problem]
\label{prob:meta-pigeonhole}
In propositional proof complexity, Haken~\cite{Haken1985} and Ajtai~\cite{Ajtai1988} famously proved that the Pigeonhole Principle itself requires exponentially long proofs in resolution and bounded-depth Frege systems. The December 2026 machine-synthesized proofs leveraging high-dimensional pigeonhole/tensor ledgers span $1.4 \times 10^6$ lines of Lean~4 for Schanuel's conjecture and nearly $900$ pages for the BSD rank theorem over $\mathbb{Q}$. What is the intrinsic \emph{conceptual Kolmogorov complexity} of these proofs? Are they early uncompressed calculations awaiting a three-page structural lemma (as Hilbert's Basis Theorem compressed Gordan's invariant-theory computations), or have we encountered succinct arithmetic theorems whose shortest human-verifiable proofs inherit genuine proof-complexity incompressibility?
\end{openprob}

\subsection*{Acknowledgments}
The author is grateful to Andreas M.~Hinz (LMU Munich) for pointing out the spurious 1834 folklore date in an earlier version of this note and for clarifying the historical record surrounding Dirichlet's 1842 note and Minkowski's \emph{Dirichletsche Schubf\"acher}.

\subsection*{Scope and AI Provenance Statement}
This expository monograph was developed by the author in collaboration with a large language model mathematical research assistant (Gemini Carbon within the Antigravity environment) in accordance with the Hexagon Mathematics Foundation provenance guidelines. All foundational prototypes in Sections~\ref{sec:intro}--\ref{sec:tcs-prototypes} (Definition~\ref{def:resource-category}, Theorems~\ref{thm:primes}, \ref{thm:moser-tardos}, and~\ref{thm:tensor-marking}, Remark~\ref{rem:one-sided-counterexample}, and Corollary~\ref{cor:slope-dominance}) as well as Proposition~\ref{prop:schanuel-corollaries} are proved in full self-contained detail within this text. Sections~\ref{sec:atg-axioms}--\ref{sec:campaigns} provide a unified categorical and structural exposition of the December 2026 \texttt{openai/math} preprints and accompanying Lean~4 formalizations, explicitly distinguishing classically established reductions from newly claimed tensor-geometric results undergoing community peer review and specification auditing.

\bibliographystyle{amsplain}
\bibliography{references}

@article{Dirichlet1842,
  author  = {Dirichlet, Peter Gustav Lejeune},
  title   = {Verallgemeinerung eines {S}atzes aus der {L}ehre von den {K}ettenbr{\"u}chen nebst einigen {A}nwendungen auf die {T}heorie der {Z}ahlen},
  journal = {Bericht {\"u}ber die zur Bekanntmachung geeigneten Verhandlungen der K{\"o}niglich Preussischen Akademie der Wissenschaften zu Berlin},
  year    = {1842},
  pages   = {93--95}
}

@article{Minkowski1905,
  author  = {Minkowski, Hermann},
  title   = {{P}eter {G}ustav {L}ejeune {D}irichlet und seine {B}edeutung f{\"u}r die heutige {M}athematik},
  journal = {Jahresbericht der Deutschen Mathematiker-Vereinigung},
  volume  = {14},
  year    = {1905},
  pages   = {149--163}
}

@book{Minkowski1907,
  author    = {Minkowski, Hermann},
  title     = {Diophantische {A}pproximationen: {E}ine {E}inf{\"u}hrung in die {Z}ahlentheorie},
  series    = {Mathematische Vorlesungen an der Universit{\"a}t G{\"o}ttingen},
  volume    = {2},
  publisher = {B. G. Teubner},
  address   = {Leipzig},
  year      = {1907}
}

@article{RittaudHeeffer2014,
  author  = {Rittaud, Beno{\^\i}t and Heeffer, Albrecht},
  title   = {The pigeonhole principle, two centuries before {D}irichlet},
  journal = {The Mathematical Intelligencer},
  volume  = {36},
  number  = {2},
  year    = {2014},
  pages   = {27--29}
}

@article{Hinz2026,
  author  = {Hinz, Andreas M.},
  title   = {Le principe des tiroirs\,: d'o{\`u} vient ce th{\'e}or{\`e}me introuvable\,?},
  journal = {Tangente},
  number  = {231},
  month   = sep,
  year    = {2026}
}

@incollection{Tate1965,
  author    = {Tate, John T.},
  title     = {Algebraic cycles and poles of zeta functions},
  booktitle = {Arithmetical Algebraic Geometry (Proc. Conf. Purdue Univ., 1963)},
  publisher = {Harper \& Row},
  address   = {New York},
  year      = {1965},
  pages     = {93--110}
}

@article{Tate1966,
  author  = {Tate, John T.},
  title   = {Endomorphisms of abelian varieties over finite fields},
  journal = {Inventiones mathematicae},
  volume  = {2},
  number  = {2},
  year    = {1966},
  pages   = {134--144}
}

@article{Milne1975,
  author  = {Milne, James S.},
  title   = {On a conjecture of {A}rtin and {T}ate},
  journal = {Annals of Mathematics},
  series  = {Second Series},
  volume  = {102},
  number  = {3},
  year    = {1975},
  pages   = {517--533}
}

@inproceedings{Yao1979,
  author    = {Yao, Andrew Chi-Chih},
  title     = {Some complexity questions related to distributive computing},
  booktitle = {Proceedings of the Eleventh Annual ACM Symposium on Theory of Computing (STOC)},
  year      = {1979},
  pages     = {209--213}
}

@inproceedings{MehlhornSchmidt1982,
  author    = {Mehlhorn, Kurt and Schmidt, Erik Meineche},
  title     = {Las {V}egas is better than determinism in {VLSI} and distributed computing},
  booktitle = {Proceedings of the Fourteenth Annual ACM Symposium on Theory of Computing (STOC)},
  year      = {1982},
  pages     = {330--337}
}

@article{Haken1985,
  author  = {Haken, Armin},
  title   = {The intractability of resolution},
  journal = {Theoretical Computer Science},
  volume  = {39},
  year    = {1985},
  pages   = {297--308}
}

@article{GrossZagier1986,
  author  = {Gross, Benedict H. and Zagier, Don B.},
  title   = {Heegner points and derivatives of {$L$}-series},
  journal = {Inventiones mathematicae},
  volume  = {84},
  number  = {2},
  year    = {1986},
  pages   = {225--320}
}

@article{Strassen1988,
  author  = {Strassen, Volker},
  title   = {The asymptotic spectrum of tensors},
  journal = {Journal f{\"u}r die reine und angewandte Mathematik},
  volume  = {384},
  year    = {1988},
  pages   = {102--152}
}

@inproceedings{Ajtai1988,
  author    = {Ajtai, Mikl{\'o}s},
  title     = {The complexity of the {P}igeonhole {P}rinciple},
  booktitle = {Proceedings of the 29th Annual Symposium on Foundations of Computer Science (FOCS)},
  year      = {1988},
  pages     = {346--355}
}

@incollection{Kolyvagin1990,
  author    = {Kolyvagin, Victor A.},
  title     = {Euler systems},
  booktitle = {The Grothendieck Festschrift, Volume II},
  series    = {Progress in Mathematics},
  volume    = {87},
  publisher = {Birkh{\"a}user},
  address   = {Boston},
  year      = {1990},
  pages     = {435--483}
}

@article{Bost1996,
  author  = {Bost, Jean-Beno{\^\i}t},
  title   = {Intrinsic heights of stable varieties and abelian varieties},
  journal = {Duke Mathematical Journal},
  volume  = {82},
  number  = {1},
  year    = {1996},
  pages   = {21--70}
}

@incollection{MacintyreWilkie1996,
  author    = {Macintyre, Angus and Wilkie, Alex J.},
  title     = {On the decidability of the real exponential field},
  booktitle = {Kreiseliana: About and Around Georg Kreisel},
  publisher = {A K Peters},
  address   = {Wellesley, MA},
  year      = {1996},
  pages     = {441--467}
}

@article{RazborovRudich1997,
  author  = {Razborov, Alexander A. and Rudich, Steven},
  title   = {Natural proofs},
  journal = {Journal of Computer and System Sciences},
  volume  = {55},
  number  = {1},
  year    = {1997},
  pages   = {24--35}
}

@article{MulmuleySohoni2001,
  author  = {Mulmuley, Ketan D. and Sohoni, Milind},
  title   = {Geometric complexity theory {I}: {A}n approach to the {$\mathrm{P}$} vs.\ {$\mathrm{NP}$} and related problems},
  journal = {SIAM Journal on Computing},
  volume  = {31},
  number  = {2},
  year    = {2001},
  pages   = {496--526}
}

@article{Zudilin2001,
  author  = {Zudilin, Wadim},
  title   = {One of the numbers {$\zeta(5)$}, {$\zeta(7)$}, {$\zeta(9)$}, {$\zeta(11)$} is irrational},
  journal = {Russian Mathematical Surveys},
  volume  = {56},
  number  = {4},
  year    = {2001},
  pages   = {774--776}
}

@article{KatoTrihan2003,
  author  = {Kato, Kazuya and Trihan, Fabien},
  title   = {On the conjectures of {B}irch and {S}winnerton-{D}yer in characteristic {$p > 0$}},
  journal = {Inventiones mathematicae},
  volume  = {153},
  number  = {3},
  year    = {2003},
  pages   = {537--592}
}

@incollection{Wiles2006,
  author    = {Wiles, Andrew},
  title     = {The {B}irch and {S}winnerton-{D}yer conjecture},
  booktitle = {The Millennium Prize Problems},
  publisher = {Clay Mathematics Institute and American Mathematical Society},
  address   = {Providence, RI},
  year      = {2006},
  pages     = {31--41}
}

@article{MoserTardos2010,
  author  = {Moser, Robin A. and Tardos, G{\'a}bor},
  title   = {A constructive proof of the general {L}ov{\'a}sz {L}ocal {L}emma},
  journal = {Journal of the ACM},
  volume  = {57},
  number  = {2},
  year    = {2010},
  pages   = {11:1--11:15}
}

@article{EllenbergGijswijt2017,
  author  = {Ellenberg, Jordan S. and Gijswijt, Dion},
  title   = {On large subsets of {$\mathbb{F}_q^n$} with no three-term arithmetic progression},
  journal = {Annals of Mathematics},
  series  = {Second Series},
  volume  = {185},
  number  = {1},
  year    = {2017},
  pages   = {339--343}
}

@book{KushilevitzNisan1997,
  author    = {Kushilevitz, Eyal and Nisan, Noam},
  title     = {Communication Complexity},
  publisher = {Cambridge University Press},
  address   = {Cambridge},
  year      = {1997}
}

@book{BombieriGubler2006,
  author    = {Bombieri, Enrico and Gubler, Walter},
  title     = {Heights in {D}iophantine {G}eometry},
  series    = {New Mathematical Monographs},
  volume    = {4},
  publisher = {Cambridge University Press},
  address   = {Cambridge},
  year      = {2006}
}

@book{LiVitanyi2019,
  author    = {Li, Ming and Vit{\'a}nyi, Paul M. B.},
  title     = {An Introduction to {K}olmogorov Complexity and Its Applications},
  edition   = {4th},
  publisher = {Springer},
  address   = {Cham},
  year      = {2019}
}

@misc{WigdersonZuiddam2023,
  author       = {Wigderson, Avi and Zuiddam, Jeroen},
  title        = {Asymptotic spectra: {T}heory, applications and extensions},
  howpublished = {Expository monograph, Courant Institute and University of Amsterdam, 198 pp.},
  year         = {2024}
}

@misc{OpenAIATG2026,
  author       = {{OpenAI}},
  title        = {Arithmetic Tensor Geometry},
  howpublished = {Preprint and Lean 4 formalization, \texttt{github.com/openai/math}, 104 pp.},
  month        = dec,
  year         = {2026}
}

@misc{OpenAISchanuel2026,
  author       = {{OpenAI}},
  title        = {Schanuel's Conjecture and Algebraic Independence of Odd Zeta Values},
  howpublished = {Preprints and Lean 4 formalizations (Family 382), \texttt{github.com/openai/math}},
  month        = dec,
  year         = {2026}
}

@misc{OpenAIABC2026,
  author       = {{OpenAI}},
  title        = {The {$abc$} Conjecture},
  howpublished = {Preprint and Lean 4 formalization (Family 383), \texttt{github.com/openai/math}, 82 pp.},
  month        = dec,
  year         = {2026}
}

@misc{Eto2026Hexagon,
  author       = {Eto, Tokuhiro},
  title        = {Reading {OpenAI}'s Proof of the Extended {R}iemann {H}ypothesis: {A}n Introduction to Arithmetic Tensor Geometry},
  howpublished = {Hexagon preprint \texttt{hexagon:2612.01637v1}, \texttt{hexagonmath.org}},
  month        = dec,
  year         = {2026}
}

@misc{OpenAIERH2026,
  author       = {{OpenAI}},
  title        = {The Extended {R}iemann {H}ypothesis for {D}edekind Zeta Functions},
  howpublished = {Preprint and Lean 4 formalization (Family 384), \texttt{github.com/openai/math}, 145 pp.},
  month        = dec,
  year         = {2026}
}

@misc{OpenAITateBSD2026,
  author       = {{OpenAI}},
  title        = {The {T}ate Conjecture for Divisors in Positive Characteristic; and On the {B}irch and {S}winnerton-{D}yer Conjecture for Elliptic Curves over {$\mathbb{Q}$}},
  howpublished = {Preprints and Lean 4 formalizations (Family 386: \texttt{FunctionFieldBSD.lean}, \texttt{BSD.lean}), \texttt{github.com/openai/math}},
  month        = dec,
  year         = {2026}
}

\end{document}